\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Estimating the acceptance probability of exact-threshold-of-threshold circuits with long top weights, and average-case lower bounds against them},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\THR}{\mathrm{THR}}
\newcommand{\ETHR}{\mathrm{ETHR}}
\newcommand{\ENP}{\mathrm{E}^{\mathrm{NP}}}
\newcommand{\IP}{\mathrm{IP}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Amp}{\mathrm{Amp}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\EncP}{\mathrm{Enc}'}
\newcommand{\tCons}{\widetilde{\mathrm{Cons}}}
\newcommand{\AFS}{A_{\mathrm{FS}}}
\newcommand{\AW}{A_{W}}
\newcommand{\cpcpp}{c_{\mathrm{pcpp}}}
\newcommand{\spcpp}{s_{\mathrm{pcpp}}}
\newcommand{\mbar}{\overline{m}}

\title{Estimating the acceptance probability of exact-threshold-of-threshold circuits with long top weights, and average-case lower bounds against them}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
An exact-threshold-of-threshold circuit computes $[\sum_iw_ig_i(x)=t]$ for linear threshold gates $g_i$ and integers $w_i$ and $t$. We give a deterministic algorithm that, for every fixed $A$ and $\varepsilon>0$, estimates within $\varepsilon$, in time $2^N/N^A$, the acceptance probability of a Boolean combination of constantly many parities and such circuits on $N$ inputs, with polynomially many bottom gates of polynomial bit length and top integers below $2^{N/(K\log_2N)}$, for all large $N$ and a constant $K$ depending on these data. Through a transfer theorem, the algorithm with an inverse-polynomial error gives, for every $c\ge1$, $0<\xi<1/4$ and $0<\beta<1-4\xi$, a language in $\mathrm{E}^{\mathrm{NP}}$, depending on $c$, $\xi$ and $\beta$, with which, at every large length $n$, every such circuit with at most $n^c$ bottom gates and top weights below $2^{n^{\beta}}$ agrees on fewer than a $1/2+n^{-\xi}$ fraction of inputs. For $\xi<1/24$, and for worst-case bounds at polynomial size, a recent unrefereed theorem of Anthropic on inner product, with a Lean proof, gives more; it gives nothing at polynomial size for $\xi\ge1/24$.
\end{abstract}

\section{Introduction}

A \emph{threshold gate} on $n$ inputs outputs $[\sum_iu_ix_i\ge\theta]$ and an \emph{exact threshold gate} outputs $[\sum_iu_ix_i=\theta]$, for real weights $u_1,\dots,u_n$ and a real threshold $\theta$; here $[A]$ is $1$ if the statement $A$ holds and $0$ otherwise. An $\ETHR\circ\THR$ circuit (read from the inputs up: threshold gates at the bottom, one exact threshold gate on top) computes $x\mapsto[\sum_{i=1}^mw_ig_i(x)=t]$ for threshold gates $g_1,\dots,g_m$ and integers $w_1,\dots,w_m$ and $t$ (a top exact threshold gate with real weights is computed by one with integer weights \cite[Theorem~6]{BHPS10}); we call the $w_i$ the \emph{top weights}. In an $\ETHR\circ\ETHR$ circuit the bottom gates are exact threshold gates, and in a $\THR\circ\THR$ circuit the top gate is a threshold gate. The class $\ENP$ consists of the languages decided in time $2^{O(n)}$ by a deterministic machine with an oracle for a language in $\mathrm{NP}$. Hansen and Podolskii \cite{HP10} began the systematic study of circuits of exact threshold gates, and name a strong lower bound for $\ETHR\circ\ETHR$ circuits as the major open problem arising from their paper \cite[Section~VI]{HP10}. Logarithms are to base~$2$ unless written $\ln$.

\paragraph{The worst case at polynomial size follows from a recent theorem on inner product.} Let $\IP_n(x,y)=\sum_{i=1}^nx_iy_i\bmod2$ on $\{0,1\}^{2n}$. A recent note from Anthropic \cite{Ant26}, accompanied by a formal proof in Lean (the note is not refereed, and we have not checked its proof), proves that there is a constant $c_0>0$ such that for every $n\ge1$ and $\alpha>0$, every $\THR\circ\THR$ circuit with real weights and $s$ gates (whose output gate may also read the inputs) that agrees with $\IP_n$ on at least a $1/2+\alpha$ fraction of the $4^n$ inputs satisfies
\[ \alpha^{-6}\cdot\log(2/\alpha)\cdot\log^2(2sn)\cdot\log(2sn/\alpha)\ \ge\ c_0\,n^{1/4} \]
\cite[Theorem~1.1]{Ant26}. Together with the containment $\ETHR\circ\ETHR\subseteq\THR\circ\THR$ in polynomial size of Hansen and Podolskii, as stated in \cite[Proposition~18(4)]{CW19}, and the fact that every threshold gate is a disjoint sum of polynomially many exact threshold gates (Lemma~\ref{lem:hp}(ii)), this gives the following. We state it for comparison; it is not a result of this note.

\begin{theorem}[{from \cite[Theorem~1.1]{Ant26} and \cite[Proposition~18]{CW19}}]\label{thm:main}
For every real $c\ge1$ and every real $\xi\in(0,1/24)$ there is $n_0$ such that for every $n\ge n_0$ the following holds. Let $F\colon\{0,1\}^{2n}\to\{0,1\}$ be of the form
\[ F(x)\ =\ b\oplus\Bigl[\,\sum_{i=1}^{m}w_i\,g_i(x)=t\,\Bigr], \]
where $b\in\{0,1\}$, $m\le n^c$, every $g_i$ is a threshold gate or an exact threshold gate on $2n$ inputs with real weights and a real threshold, and $w_1,\dots,w_m$ and $t$ are integers, with no bound on their size. Then $F$ agrees with $\IP_n$ on fewer than $(1/2+n^{-\xi})\,4^n$ inputs; in particular $F\ne\IP_n$.
\end{theorem}

The short deduction is written out in Section~\ref{sec:avg}. Theorem~\ref{thm:main} is stated at polynomial size, the size that Theorem~\ref{thm:avg} concerns; with an explicit size bound for the containment of \cite[Proposition~18(4)]{CW19} the same deduction gives bounds for larger circuits, which we do not state. So, for every fixed $c\ge1$, for every large $n$ and with no restriction on the integer top weights, $\IP_n$, a function in $\mathrm{P}$ on $2n$ inputs, has no $\ETHR\circ\THR$ or $\ETHR\circ\ETHR$ circuit with at most $n^c$ bottom gates, and no such circuit, nor its negation, agrees with it on a $1/2+n^{-\xi}$ fraction of the inputs for any fixed $\xi<1/24$; for $\THR\circ\THR$ circuits, \cite[Theorem~1.1]{Ant26} gives size $2^{\Omega(n^{1/12})}$ for every constant advantage $\alpha$. A manuscript of Williams \cite{Wil26}, dated 13 December 2026, states that every $\ETHR\circ\THR$ or $\ETHR\circ\ETHR$ circuit computing the negation of disjointness requires $2^{\Omega(n)}$ gates, with no restriction on the weights; its proof takes as black boxes theorems on tensors from two OpenAI manuscripts \cite{OAI26b,OAI26c}, which are unrefereed.

\paragraph{What this note proves.} This note gives an algorithm that estimates the acceptance probability of these circuits when the top weights have up to $N/(K\log N)$ bits (Theorem~\ref{thm:alg} and Corollary~\ref{cor:alg}), and, from it, an average-case lower bound at every large input length for a language in $\ENP$, for every $\xi<1/4$ and every $\beta<1-4\xi$: top weights below $2^{n^{\beta}}$ and advantage $n^{-\xi}$ (Theorem~\ref{thm:avg}). Two of these are not implied by Theorem~\ref{thm:main}: the algorithm itself, an estimate of an acceptance probability, which no lower bound gives; and the average-case bound for $1/24\le\xi<1/4$, where the inequality of \cite[Theorem~1.1]{Ant26} excludes nothing (Section~\ref{sec:avg}, Scope). For $\xi<1/24$, Theorem~\ref{thm:main} implies Theorem~\ref{thm:avg}, with inner product, a function in $\mathrm{P}$, in place of the language in $\ENP$ and no bound on the weights. Worst-case lower bounds at fixed polynomial size for a language in $\ENP$ could also be derived from Theorem~\ref{thm:alg} by the algorithmic method of \cite{Wil14a,CW19}; Theorem~\ref{thm:main} implies them, and they are not stated here. Throughout, $N$ is the number of inputs of the algorithm and $n$ the input length in the lower bounds; $\varepsilon$ is the additive error of the estimate, $N^A$ the saving over the time $2^N$, and $K$ the constant of Corollary~\ref{cor:alg}(ii). The algorithm is stated with its two parameters free: $k$, the number of inputs that are summed out, and $P$, the size of the primes.

\begin{theorem}\label{thm:alg}
Let $r\ge1$, $q\ge0$ and $c\ge1$ be integers. There are integers $c'\ge1$, depending only on $c$, and $a\ge1$, depending only on $r,q,c$, and a deterministic algorithm with the following property. Let $N\ge2$, $k$ and $P$ be integers such that
\begin{enumerate}[(H1)]
\item[(H1)] $1\le k\le N/2$;
\item[(H2)] $P\ge P_0$, where $P_0\ge10$ is an absolute constant such that for every $P\ge P_0$ at least $P/(3\ln P)$ primes lie in $(P/2,P]$;
\item[(H3)] $2k+\log P+(2E-1)\,r\,(P-1)\,(c+c'+1)\log N\ \le\ (N-k)/100$, where $E=\lfloor k/\log(P/2)\rfloor+1$.
\end{enumerate}
The input consists of $N$, $k$, $P$ and the following data, every integer written in binary:
\begin{enumerate}[(a)]
\item threshold gates $g_1,\dots,g_m$ on $N$ inputs, $m\le N^c$, each given by integer weights and an integer threshold of absolute value at most $2^{N^c}$;
\item integers $w_{j,i}$ and $t_j$ ($1\le j\le r$, $1\le i\le m$) of absolute value less than $2^N$, which define the forms $Y_j(x)=\sum_{i=1}^mw_{j,i}g_i(x)-t_j$;
\item sets $S_1,\dots,S_q\subseteq\{1,\dots,N\}$ and a function $\Phi\colon\{0,1\}^{r+q}\to\{0,1\}$.
\end{enumerate}
The algorithm runs in time at most $2^{N-k}\cdot N^{a}$ and outputs a rational number that differs from
\[ p^*=\Pr_{x\in\{0,1\}^N}\Bigl[\Phi\bigl([Y_1(x)=0],\dots,[Y_r(x)=0],\ \textstyle\bigoplus_{i\in S_1}x_i,\dots,\bigoplus_{i\in S_q}x_i\bigr)=1\Bigr] \]
by at most $3r(B+c\log N+1)/P$, for every real $B\ge0$ such that all $|w_{j,i}|$ and $|t_j|$ are less than $2^{B}$.
\end{theorem}

A constant $P_0$ as in (H2) exists by the prime number theorem. The algorithm does not use $B$. The bound $2^N$ in~(b) loses nothing: if a top integer had absolute value at least $2^N$, every admissible $B$ would exceed $N$, which is at least $P$ by (H3), and the error bound would exceed $1$. For $r=0$ there are no forms, and an algorithm outputs $p^*$ itself in time $2^q\cdot N^{O(1)}$ (Remark~\ref{rem:r0}). Theorem~\ref{thm:alg} puts no bound on the degree $c$ of the polynomial size, and the weights of the bottom gates enter only through their description length. Two choices of the parameters give the following.

\begin{corollary}\label{cor:alg}
Let $r,q\ge0$ be integers with $r+q\ge1$, let $c\ge1$ be an integer, and consider inputs \textup{(a)--(c)} as in Theorem~\ref{thm:alg}.
\begin{enumerate}[(i)]
\item Let $\delta\in(0,1/2)$ and $\eta\in(0,1-2\delta)$. For all sufficiently large $N$, if all $|w_{j,i}|$ and $|t_j|$ are less than $2^{N^{1-2\delta-\eta}/(6r)}$ (no condition if $r=0$), then a deterministic algorithm outputs a number within $N^{-\delta}$ of $p^*$ in time $2^{N-N^{\delta}}\cdot N^{O(1)}$.
\item Let $A\ge1$ be an integer and $\varepsilon\in(0,1)$, and put $K=1200\,(4A+3)\,r^2\,(c+c'+1)/\varepsilon$, with $c'$ as in Theorem~\ref{thm:alg}. For all sufficiently large $N$, if all $|w_{j,i}|$ and $|t_j|$ are less than $2^{N/(K\log N)}$ (no condition if $r=0$), then a deterministic algorithm outputs a number within $\varepsilon$ of $p^*$ in time at most $2^{N}\cdot N^{a-A}$, where $a$ depends only on $r,q,c$ and not on $A$ or $\varepsilon$.
\end{enumerate}
\end{corollary}

\paragraph{Scope.} Part~(i) trades a small error for a large saving; part~(ii) gives a constant error and a saving of a fixed power of $N$, with longer top weights. Since $a$ does not depend on $A$ or $\varepsilon$, part~(ii) applied with $A+a$ in place of $A$ gives time at most $2^N/N^A$ for every integer $A\ge1$, with $K$ then depending on $r$, $q$, $c$, $A$ and $\varepsilon$; this is the form stated in the abstract. Corollary~\ref{cor:poly} in Section~\ref{sec:avg} is a third choice, with an inverse-polynomial error, and is the one the average-case bound uses. In each case nothing is claimed for top integers at or above the bound of the case, which is $2^{o(N)}$. For circuits with many bottom gates this restricts the representation of the top gate: an exact threshold gate on $m$ inputs with real weights is computed by one with integer weights of absolute value at most $m^{m/2+1}$, and some exact threshold gates require an integer weight of magnitude $m^{m/2}/2^{m(2-o(1))}$ \cite[Theorems~6 and~7]{BHPS10}, which exceeds $2^{N/(K\log N)}$ once $m\ge N$ and $N$ is large (for the top gate as a gate on $m$ free inputs).

\paragraph{Average case.} For every real $c\ge1$, every $\xi\in(0,1/4)$ and every $\beta\in(0,1-4\xi)$ there is a language in $\ENP$ such that, for every large $n$, every function $b\oplus[\sum_{i=1}^mw_ig_i(x)=t]$ with $b\in\{0,1\}$, $m\le n^c$, threshold or exact threshold gates $g_i$ with real weights, and integers $w_i,t$ with $|w_i|<2^{n^{\beta}}$, agrees with it on fewer than a $1/2+n^{-\xi}$ fraction of the inputs of length~$n$ (Theorem~\ref{thm:avg}). It follows from Theorem~\ref{thm:alg}, used with a saving of a fixed power of $N$ and an inverse-polynomial error (Corollary~\ref{cor:poly}), through a transfer theorem in the manner of Chen, Lyu and Williams \cite{CLW20} (Theorem~\ref{thm:transfer}, proved in Appendix~\ref{app:transfer}).

\paragraph{Idea of the proof.} A nonzero integer $Y$ with $|Y|<2^{B}$ is divisible by fewer than $B/\log(P/2)$ primes $p\in(P/2,P]$, while $0$ is divisible by all of them. So the acceptance probability is, up to an error of order $B/P$, the average over these primes of the probability with each event $[Y_j=0]$ replaced by $[p\mid Y_j]$. By Fermat's little theorem $[p\mid Y_j]\equiv1-Y_j^{\,p-1}\pmod p$, a polynomial of degree $p-1$ in the bottom gates. Let $k$ be a number of inputs that the algorithm sums out by brute force, and let $e$ be the least integer with $p^e>2^k$. A modulus-amplifying polynomial \cite{BT91} (Lemma~\ref{lem:amp}) lifts the congruence from $p$ to $p^e$, so that the number of accepting settings of the $k$ inputs, which is at most $2^k$, can be read modulo $p^e$ from a sum of products of threshold gates of the other $N-k$ inputs. Results of \cite{HP10,CW19} turn each product into a disjoint sum of exact threshold gates (a sum in which at most one term is $1$ on each input), and an algorithm of Williams \cite{Wil14b}, in the form of Lemma~\ref{lem:table} (the statement of Chen, Tal and Wang \cite[Lemma~3.10]{CTW26} for gates given by integers of polynomially many bits), evaluates the resulting circuit on all $2^{N-k}$ inputs in time $2^{N-k}N^{O(1)}$, provided it has at most $2^{(N-k)/100}$ gates. With $k$ a constant multiple of $\log N$ the exponent $e$ is bounded by a constant, the number of gates is $2^{O(P\log N)}$, and primes of size $N/(K_1\log N)$ fit under this bound, for a constant $K_1$ fixed in the proof of Corollary~\ref{cor:alg}. The average-case bound needs the algorithm only for conjunctions of four circuits of the class, with an inverse-polynomial error and a saving of a fixed power of $N$; because the saving is only a fixed power, every polynomial factor of the transfer has to be fixed before the power is chosen.

\paragraph{Credit.} Theorem~\ref{thm:alg} follows the standard scheme for counting algorithms of this kind (a low-degree integer polynomial in the bottom gates, modulus amplification, a block of inputs summed out by brute force, and evaluation of the rest on all inputs at once), which \cite[Section~2]{CTW26} describes and traces back to Williams \cite{Wil14a}; it uses \cite[Lemmas~3.4, 3.10 and~3.12]{CTW26}, which are due to \cite{HP10,CW19,Wil14b,BT91}, and reduces the top exact threshold gate modulo every prime of an interval and averages over these primes, as the proof of \cite[Theorem~3]{CW19} does with polynomially large primes; here the primes have size at most of order $N/\log N$, since the reduced gate is expanded as a polynomial of degree $p-1$ in the bottom gates.

\section{Preliminaries}\label{sec:prelim}

Probabilities over inputs are with respect to the uniform distribution. A \emph{Boolean circuit} is a circuit of AND, OR and NOT gates of fan-in at most two, and its size is its number of gates. A language $L\subseteq\{0,1\}^*$ is \emph{computed on $\{0,1\}^n$} by a circuit with $n$ inputs if the circuit outputs $1$ exactly on the strings of $L$ of length $n$.

\paragraph{Machine model.} A \emph{random-access Turing machine} is the machine of \cite[Definition~1]{GS89}: it has a main tape, an address tape and an auxiliary tape; the head of the main tape is always on the cell whose number is the content of the address tape; and one instruction reads the three observed symbols, writes three symbols, moves the heads of the address tape and of the auxiliary tape, and changes the state. An input of length $n$ is written in cells $0,\dots,n-1$ of the main tape, all other cells of the main tape hold $0$, and $n$ is written in binary on the auxiliary tape. Running times of algorithms are measured on random-access Turing machines with address and auxiliary tapes of length logarithmic in the running time. The cited algorithms are stated in their sources without a machine model. We use them under the following convention: each of them runs on such a machine within its stated time bound $T$ times a factor $(\log T)^{b}$, for an absolute constant $b$. A step of a random-access machine with words of $O(\log T)$ bits costs $(\log T)^{O(1)}$ steps of such a machine, by the proofs of \cite[Lemmas~1 and~3]{GS89}, which are stated there for words of $O(\log n)$ bits on inputs of length $n$. Every running-time bound below absorbs such a factor in a power of the input length.

\paragraph{Gates.} Threshold gates and exact threshold gates have real weights and thresholds unless integers are specified. On Boolean inputs a strict inequality also defines a threshold gate: the form $u\cdot x$ takes finitely many values on $\{0,1\}^n$, so $[u\cdot x>\theta]=[u\cdot x\ge\theta']$, where $\theta'$ is the least value of $u\cdot x$ above $\theta$, or a number above every value if there is none.

\begin{lemma}[{Muroga, Toda and Takasu \cite{MTT61}, as stated in \cite[Lemma~3.2]{CTW26}}]\label{lem:muroga}
For every threshold gate on $n$ input bits there is a threshold gate computing the same function whose weights and threshold are integers in the range $\pm n^n$.
\end{lemma}

\paragraph{Cited results on exact threshold gates.} The next three lemmas restate \cite[Lemmas~3.4(1), 3.4(2), 3.10 and~3.12]{CTW26}. In Lemma~\ref{lem:hp} the gates are given by integer weights and thresholds, and a list of gates on $n$ inputs has \emph{polynomial description} if its total bit length is at most a fixed polynomial in $n$; the polynomials bounding the output and the running time depend on that polynomial.

\begin{lemma}[{\cite{HP10,CW19}, as stated in \cite[Lemma~3.4]{CTW26}}]\label{lem:hp}
There are deterministic polynomial-time algorithms for the following two tasks.
\begin{enumerate}[(i)]
\item Given exact threshold gates $h_1,\dots,h_d$ on $n$ inputs with polynomial description, output an exact threshold gate that computes $h_1\wedge\dots\wedge h_d$.
\item Given a threshold gate $g$ on $n$ inputs with polynomial description, output exact threshold gates $h_1,\dots,h_\mu$ on the same inputs such that on every input at most one $h_l$ outputs $1$, and $g=h_1+\dots+h_\mu$.
\end{enumerate}
\end{lemma}

A $1\mathrm{hotSUM}$ gate on $S$ inputs has $S+1$ output wires, and its $i$-th output wire ($0\le i\le S$) is $1$ if and only if exactly $i$ of its inputs are $1$ \cite[Definition~3.1]{CTW26}. So the output of a $1\mathrm{hotSUM}\circ\ETHR$ circuit on an input names the number of its exact threshold gates that output $1$ there.

\begin{lemma}[{Williams \cite{Wil14b}, as stated in \cite[Lemma~3.10]{CTW26}}]\label{lem:table}
Let $\kappa\ge1$. There is a constant $a_W$, depending only on $\kappa$, such that for every $n\ge2$ the following holds. Given a $1\mathrm{hotSUM}\circ\ETHR$ circuit on $n$ inputs with at most $2^{n/100}$ exact threshold gates, each given by integer weights and an integer threshold of at most $n^{\kappa}$ bits in total, the table that lists, for every input, the number of exact threshold gates that output $1$ can be printed in deterministic time $2^n\cdot n^{a_W}$.
\end{lemma}

In \cite[Lemma~3.10]{CTW26} the gates have real parameters, no encoding is fixed, and the time bound is written $2^n\cdot\mathrm{poly}(n)$. Lemma~\ref{lem:table} is that statement for gates given by integers of polynomial bit length, with the dependence of the polynomial on the bit length made explicit; \cite[Theorem~1.5]{Wil14b} states this dependence for depth-two threshold circuits with integer weights in $[-2^{n^k},2^{n^k}]$, with time $2^n\cdot\mathrm{poly}(n^k)$. Theorem~1.5 is derived there from \cite[Theorem~3.1]{Wil14b}: a depth-two threshold circuit with at most $\nu^{1/12}$ gates is evaluated on all $\nu^2$ points of a product of two sets of $\nu$ partial assignments in time $\nu^2\cdot\mathrm{poly}(\log W_o,\log\nu)+\nu^{13/12}\cdot\mathrm{poly}(\log\nu,\log W_b)$, where $W_b$ and $W_o$ bound the absolute values of the bottom and of the top weights, and the proof computes the value of the top linear form at every point. For gates given by integers, $[\ell=t]=[\ell\ge t]-[\ell\ge t+1]$, so the number of exact threshold gates that output $1$ is such a linear form, with top weights $\pm1$ and twice as many gates; for $n<100$ the circuit has at most one exact threshold gate (as $2^{n/100}<2$), which is evaluated on all $2^n$ inputs directly. The proofs below need the exponent $a_W$ to be independent of the number of gates, as it is in this bound.

\begin{lemma}[{Beigel and Tarui \cite{BT91}, as stated in \cite[Lemma~3.12]{CTW26}}]\label{lem:amp}
For every integer $e\ge1$ there is a polynomial $\Amp_e\in\Z[X]$ of degree $2e-1$ such that for every integer $M>1$ and every integer $a$: if $a\equiv0\pmod M$ then $\Amp_e(a)\equiv0\pmod{M^e}$, and if $a\equiv1\pmod M$ then $\Amp_e(a)\equiv1\pmod{M^e}$. A deterministic algorithm outputs $\Amp_e$ in time $\mathrm{poly}(e)$.
\end{lemma}

\paragraph{A short probabilistically checkable proof.} Appendix~\ref{app:transfer} uses the following theorem, which turns the question whether a verifier accepts some witness into the question whether a small circuit, which may query a truth table $O$ of exponential length, is unsatisfiable; if no witness exists, the circuit is satisfied almost everywhere whatever $O$ is.

\begin{theorem}[{Short PCP of Ben-Sasson and Viola \cite{BSV14}, in the form stated by Murray and Williams \cite[Section~5]{MW18}}]\label{thm:pcp}
Let $d\ge1$. For every verifier algorithm $V(x,y)$ running in time $T(n)$ on inputs with $|x|=n$, where $T(n)\ge n$, $n\le(\log_2T(n))^{d}$ for every $n$, and $T(n)$ is computable from $n$ in time $\mathrm{poly}(n,\log T(n))$, there is an algorithm running in time $\mathrm{poly}(n,\log T(n))$ which, given $x\in\{0,1\}^n$, outputs an oracle circuit $C_x^{O}$ such that:
\begin{enumerate}[(i)]
\item $C_x^{O}$ has $\ell=\log_2T(n)+O(\log\log T(n))$ inputs and size $\mathrm{poly}(n,\log T(n))$, and each oracle gate of $C_x^{O}$ has $\ell$ inputs (the constants in $O(\cdot)$ and $\mathrm{poly}$ depend on $V$, $T$ and $d$);
\item if some $y$ of length $T(n)$ makes $V(x,y)$ accept, then there is an oracle $O\colon\{0,1\}^{\ell}\to\{0,1\}$ such that $C_x^{O}$ is unsatisfiable;
\item if $V(x,y)$ rejects for every $y$ of length $T(n)$, then for every oracle $O\colon\{0,1\}^{\ell}\to\{0,1\}$ the circuit $C_x^{O}$ has at least $2^{\ell}(1-1/n)$ satisfying assignments.
\end{enumerate}
\end{theorem}

Murray and Williams state Theorem~\ref{thm:pcp} without the condition $n\le(\log_2T(n))^d$, as a consequence of \cite[Theorem~1.1]{BSV14}. Nag \cite[Remark~D.1]{Nag26a} points out that, as printed, that theorem (with $\mathrm{poly}(r)$ queries) is stronger than its proof gives when $T$ is polynomial in $n$. The construction in \cite[Section~4.4]{BSV14} has $\mathrm{poly}(n,\log T)$ queries, a decision circuit of size $\mathrm{poly}(n,\log T)$ and proof length $T\cdot\mathrm{poly}(n,\log T)$; when $n\le(\log_2T)^d$ these are $\mathrm{poly}(\log T)$ and $T(\log T)^{O(1)}$, and the circuit that negates the decision circuit applied to the answers of the oracle to the queries gives Theorem~\ref{thm:pcp}. For every $T(n)\ge n$, see \cite[Theorem~2.5]{BGHSV05} and \cite[Appendix~D]{Nag26a}; we do not use that range. Appendix~\ref{app:transfer} uses Theorem~\ref{thm:pcp} with $d=G+1$.

\section{The algorithm}\label{sec:alg}

For a real number $P\ge4$ let $\cP=\cP(P)$ be the set of primes in the interval $(P/2,P]$.

\begin{lemma}[Averaging over primes]\label{lem:avg}
Let $\Omega$ be a finite set, $r\ge0$ an integer, and $B'\ge0$ and $P\ge4$ real numbers. Let $Y_1,\dots,Y_r\colon\Omega\to\Z$ satisfy $|Y_j(x)|<2^{B'}$ for all $j$ and $x$, and let $\Psi\colon\{0,1\}^r\times\Omega\to\{0,1\}$. For $x\in\Omega$ and a prime $p$ put $v(x)=([Y_j(x)=0])_{j\le r}$ and $v_p(x)=([p\mid Y_j(x)])_{j\le r}$. Then $\cP\ne\emptyset$ and
\[ \Bigl|\ \#\{x:\Psi(v(x),x)=1\}\ -\ \frac1{|\cP|}\sum_{p\in\cP}\#\{x:\Psi(v_p(x),x)=1\}\ \Bigr|\ \le\ \frac{|\Omega|\cdot r\cdot B'}{|\cP|\cdot\log_2(P/2)}. \]
\end{lemma}

\begin{proof}
The integer $n_0=\lfloor P/2\rfloor$ is at least $2$, so by Bertrand's postulate there is a prime $p$ with $n_0<p<2n_0$; then $p>P/2$ and $p<P$, so $\cP\ne\emptyset$. Fix $x\in\Omega$. If $Y_j(x)=0$ then $p\mid Y_j(x)$ for every $p$, so $v_p(x)\ne v(x)$ only if $p$ divides some nonzero $Y_j(x)$. A nonzero integer $Y$ with $|Y|<2^{B'}$ that is divisible by $\tau$ distinct primes of $\cP$ satisfies $(P/2)^{\tau}\le|Y|<2^{B'}$, so $\tau<B'/\log_2(P/2)$; here $\log_2(P/2)\ge1$. Hence at most $r\cdot B'/\log_2(P/2)$ primes $p\in\cP$ have $v_p(x)\ne v(x)$. Since $\Omega$ is finite, the left side of the claim is the absolute value of
\[ \frac1{|\cP|}\sum_{p\in\cP}\sum_{x\in\Omega}\bigl(\Psi(v(x),x)-\Psi(v_p(x),x)\bigr), \]
in which a term is $0$ unless $v_p(x)\ne v(x)$ and has absolute value at most $1$ otherwise. Summing over $x$ gives the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alg}]
\emph{Overview.} (i) For one prime $p$, the bit $[p\mid Y_j]$ is $1-Y_j^{\,p-1}$ modulo $p$, a polynomial in the bottom gates. (ii) Summing this polynomial, after amplification, over the $2^k$ settings of the first $k$ inputs counts the accepting settings; the count is at most $2^k$, so it is determined by its residue modulo $p^e>2^k$. (iii) For each setting $y$ of the other $N-k$ inputs, that residue is the number, modulo $p^e$, of gates of an explicit list of exact threshold gates on $y$ that output $1$, and Lemma~\ref{lem:table} tabulates this number for all $2^{N-k}$ settings $y$ at once. (iv) Condition~(H3) says that the list has at most $2^{(N-k)/100}$ gates. (v) Averaging over the primes in place of the exact tests costs an error of order $B/P$ (Lemma~\ref{lem:avg}).

\emph{Constants.} Let $N$, $k$, $P$ satisfy (H1), (H2), (H3), and put $n'=N-k$, so that $N/2\le n'$; also $n'\ge200k\ge200$, because the left side of (H3) is at least $2k$. A threshold gate on $n'$ inputs with integer weights of absolute value at most $2^{N^c}$ and an integer threshold of absolute value at most $(k+1)2^{N^c}$ has a description of at most $(n'+1)((2n')^c+2n'+2)$ bits, a polynomial in $n'$ fixed by $c$. By Lemma~\ref{lem:hp}(ii) there is an integer $c'\ge1$, depending only on $c$, such that this gate equals $h_1+\dots+h_\mu$ for exact threshold gates $h_l$ on the same inputs, at most one of which outputs $1$ on each input, with $\mu\le N^{c'}$ and with at most $N^{c'}$ bits for each $h_l$. By Lemma~\ref{lem:hp}(i) there is $c''$, depending only on $c$, such that the conjunction of at most $n'$ such gates $h_l$ is one exact threshold gate of at most $n'^{c''}$ bits. Let $a_W$ be the constant of Lemma~\ref{lem:table} for $\kappa=c''$. These are the $c'$ of the statement and the constants behind $a$.

Write $\chi_j(x)=\bigoplus_{i\in S_j}x_i$ and $\chi(x)=(\chi_1(x),\dots,\chi_q(x))$, and let $\cP=\cP(P)$. Split the input as $x=(x_I,y)$, where $x_I\in\{0,1\}^k$ consists of the first $k$ coordinates and $y\in\{0,1\}^{n'}$ of the others. A parity $\chi_j$ depends on both parts, while the table of Lemma~\ref{lem:table} is indexed by $y$ alone; so the algorithm guesses the part $o_j$ of $\chi_j$ that comes from $y$, runs once for each of the $2^q$ guesses $o$, and for each $y$ reads off the run whose guess is right. (For example, if $k=1$ and $S_1=\{1,N\}$, then $\chi_1(x)=x_1\oplus x_N$, the part from $y$ is $x_N$, and the first coordinate of $u(x_1,o)$ below is $o_1\oplus x_1$.) For $x_I\in\{0,1\}^k$ and $o\in\{0,1\}^q$ let $u(x_I,o)\in\{0,1\}^q$ be the vector with coordinates $o_j\oplus\bigoplus_{i\in S_j,\,i\le k}x_i$, and for $y\in\{0,1\}^{n'}$ let $o(y)$ be the vector with coordinates $\bigoplus_{i\in S_j,\,i>k}x_i$, which are parities of coordinates of $y$. Then
\begin{equation}\label{eq:par}
u(x_I,o(y))=\chi(x_I,y).
\end{equation}

\emph{Exponents.} For $p\in\cP$ let $e=e_p$ be the least positive integer with $p^e>2^k$. Since $p^e>2^k$ if and only if $e>k/\log p$, and $p>P/2$,
\begin{equation}\label{eq:E}
e_p=\lfloor k/\log p\rfloor+1\le\lfloor k/\log(P/2)\rfloor+1=E,\qquad p^{e_p}\le p\cdot2^k\le P\cdot2^k;
\end{equation}
the second bound holds because $p^{e_p-1}\le2^k$ by the minimality of $e_p$.

\emph{Step 1: a polynomial for each prime.} For $u\in\{0,1\}^q$ let $\Phi_u\in\Z[z_1,\dots,z_r]$ be the multilinear polynomial
\[ \Phi_u(z)=\sum_{a\in\{0,1\}^r}\Phi(a,u)\prod_{j:\,a_j=1}z_j\prod_{j:\,a_j=0}(1-z_j), \]
which has degree at most $r$ and agrees with $\Phi(\cdot,u)$ on $\{0,1\}^r$. Fix $p\in\cP$ and $o\in\{0,1\}^q$ and define, for $x=(x_I,y)$,
\[ F(x)=\Phi_{u(x_I,o)}\bigl(1-Y_1(x)^{p-1},\dots,1-Y_r(x)^{p-1}\bigr)\in\Z. \]
By Fermat's little theorem $1-Y^{p-1}\equiv[p\mid Y]\pmod p$ for every integer $Y$. Since $\Phi_u$ has integer coefficients, $F(x)\equiv\Phi_{u(x_I,o)}(v_p(x))=\Phi(v_p(x),u(x_I,o))\pmod p$, where $v_p(x)=([p\mid Y_j(x)])_{j\le r}$. The right side is $0$ or $1$, so by Lemma~\ref{lem:amp} with $M=p$,
\[ \Amp_e(F(x))\equiv\Phi(v_p(x),u(x_I,o))\pmod{p^e}. \]
Let $N_{p,o}(y)$ be the number of $x_I\in\{0,1\}^k$ with $\Phi(v_p(x_I,y),u(x_I,o))=1$. Then
\begin{equation}\label{eq:count}
\sum_{x_I\in\{0,1\}^k}\Amp_e(F(x_I,y))\equiv N_{p,o}(y)\pmod{p^e},\qquad 0\le N_{p,o}(y)\le2^k<p^e.
\end{equation}

\emph{Step 2: a circuit that counts.} Fix also $x_I$. Each $Y_j$ is an integer linear combination of $g_1,\dots,g_m$ and the constant $1$, so $\Amp_e(F(x_I,y))$ is the value at $(g_1(x_I,y),\dots,g_m(x_I,y))$ of a polynomial with integer coefficients of degree at most
\begin{equation}\label{eq:deg}
d=(2e-1)\,r\,(p-1)\ \le\ (2E-1)\,r\,(P-1)\ \le\ (N-k)/100\ \le\ n',
\end{equation}
by \eqref{eq:E} and (H3). The gate values are $0$ or $1$. Expand this polynomial into monomials in $g_1,\dots,g_m$; since $g_i^{b}=g_i$ for $b\ge1$ on these values, every monomial becomes a product over a set $T$ of at most $d$ distinct gates. Collecting the coefficients of each $T$ and reducing them modulo $p^e$ gives integers $a_T\in[0,p^e)$, for the sets $T\subseteq\{1,\dots,m\}$ with $|T|\le d$, such that
\begin{equation}\label{eq:multi}
\Amp_e(F(x_I,y))\equiv\sum_{T}a_T\prod_{i\in T}g_i(x_I,y)\pmod{p^e}\qquad\text{for every }y.
\end{equation}
There are at most $(m+1)^d$ sets $T$, and the $a_T$ depend on $p$, $o$ and $x_I$. For fixed $x_I$ the function $y\mapsto g_i(x_I,y)$ is a threshold gate on $n'$ inputs with integer weights of absolute value at most $2^{N^c}$ and a threshold of absolute value at most $(k+1)2^{N^c}$. By the choice of $c'$ it equals $h_{i,1}+\dots+h_{i,\mu}$ with exact threshold gates $h_{i,l}$ of which at most one outputs $1$ on each input, where $\mu\le N^{c'}$. Hence
\[ \prod_{i\in T}g_i(x_I,y)=\sum_{(l_i)_{i\in T}}\ \prod_{i\in T}h_{i,l_i}(y), \]
and at most one term on the right is $1$. Since $|T|\le d\le n'$, each product on the right is computed by one exact threshold gate on $y$ of at most $n'^{c''}$ bits (for $T=\emptyset$ take the gate $[0=0]$). Let $\cG=\cG_{p,o}$ be the list that contains, for every $x_I$, every $T$ and every tuple $(l_i)_{i\in T}$, exactly $a_T$ copies of this gate. Each gate of $\cG$ outputs $0$ or $1$, so the number $M_{p,o}(y)$ of gates of $\cG$ that output $1$ on $y$ is $\sum_{x_I}\sum_Ta_T\prod_{i\in T}g_i(x_I,y)$. By \eqref{eq:multi} and \eqref{eq:count} it satisfies $M_{p,o}(y)\equiv N_{p,o}(y)\pmod{p^e}$, so $N_{p,o}(y)$ is the remainder of $M_{p,o}(y)$ modulo $p^e$.

The list $\cG$ has at most $S_{\cG}=2^k(m+1)^d\mu^dp^e$ gates. Since $m+1\le N^c+1\le N^{c+1}$, by \eqref{eq:E}, \eqref{eq:deg} and (H3),
\[ \log S_{\cG}\ \le\ k+(2E-1)\,r\,(P-1)\bigl((c+1)\log N+c'\log N\bigr)+k+\log P\ \le\ n'/100. \]
So Lemma~\ref{lem:table}, with $n'$ inputs and $\kappa=c''$, prints the table of $M_{p,o}(y)$ for all $y\in\{0,1\}^{n'}$ in time $2^{n'}\cdot n'^{a_W}$.

\emph{Step 3: the output.} For each $p\in\cP$ the algorithm computes the tables of $M_{p,o}$ for all $o\in\{0,1\}^q$ and the number
\[ c_p=\sum_{y\in\{0,1\}^{n'}}N_{p,o(y)}(y)=\#\{x\in\{0,1\}^N:\ \Phi(v_p(x),\chi(x))=1\}, \]
where the second equality is the definition of $N_{p,o}$ together with \eqref{eq:par}. It outputs $2^{-N}|\cP|^{-1}\sum_{p\in\cP}c_p$.

\emph{Error.} Since $m\le N^c$ and $|w_{j,i}|,|t_j|<2^B$, every $|Y_j(x)|$ is less than $(N^c+1)2^B\le2^{B'}$ with $B'=B+c\log N+1$. Apply Lemma~\ref{lem:avg} with $\Omega=\{0,1\}^N$ and $\Psi(v,x)=\Phi(v,\chi(x))$: the output differs from $p^*$ by at most $rB'/(|\cP|\log(P/2))$. By (H2), $|\cP|\ge P/(3\ln P)$, and $\ln P\le\log(P/2)$ for $P\ge10$. So the error is at most $3rB'/P$.

\emph{Time.} By (H3), $P-1\le(N-k)/100$, so $P\le N$. By~(b) all $r(m+1)$ of the integers $w_{j,i}$ and $t_j$ have at most $N$ bits, so the input has $N^{O(1)}$ bits, and their residues modulo each $p^{e_p}$ are computed in $N^{O(1)}$ steps each. There are at most $N$ primes $p$ and $2^q$ vectors $o$; the primes, the exponents $e_p\le k+1$ and the polynomials $\Amp_e$ are computed in time polynomial in $N$. Fix $p$ and $o$. For each $x_I$ the coefficients $a_T$ are computed by arithmetic modulo $p^e$ on polynomials in $g_1,\dots,g_m$ kept in multilinear form: the powers $Y_j^{p-1}$ by repeated squaring, then $\Phi_u$, then $\Amp_e$ by Horner's rule. Every intermediate polynomial has degree at most $d$ and hence at most $(m+1)^d$ monomials, there are $N^{O(1)}$ multiplications, and one multiplication costs $(m+1)^{2d}N^{O(1)}$ steps; over all $x_I$ this is at most $2^k(m+1)^{2d}N^{O(1)}\le S_{\cG}^2N^{O(1)}$ steps. The gates of $\cG$ are written in $S_{\cG}\cdot N^{O(1)}$ steps by the algorithms of Lemma~\ref{lem:hp}. The table costs $2^{n'}n'^{a_W}$ steps, and reducing its entries modulo $p^e$ and adding the entries selected by $o(y)$ costs $2^{n'}N^{O(1)}$ steps. Here every exponent $O(1)$ depends only on $r$, $q$ and $c$, and $S_{\cG}^2\le2^{n'/50}\le2^{n'}$. The total is at most $2^{N-k}\cdot N^{a}$ for an integer $a$ that depends only on $r,q,c$; constant factors are absorbed using $N\ge2$.
\end{proof}

\begin{remark}\label{rem:r0}
If $r=0$, the map $\chi\colon\{0,1\}^N\to\{0,1\}^q$ is linear over the field with two elements, so $\chi(x)$ is uniformly distributed on the image $U$ of $\chi$, and $p^*=|U|^{-1}\sum_{u\in U}\Phi(u)$. An algorithm computes $U$ by Gaussian elimination and outputs this number in time $2^q\cdot N^{O(1)}$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:alg}]
If $r=0$, use Remark~\ref{rem:r0}; its running time is below both bounds for large $N$. Let $r\ge1$. In both parts we choose $k$ and $P$, check (H1), (H2), (H3) for all sufficiently large $N$, and apply Theorem~\ref{thm:alg}.

\emph{Part (i).} Since $\eta<1-2\delta$ we have $1-\delta-\eta>\delta$. Fix rational numbers $\alpha,\rho$ with $\delta<\alpha<\delta+\eta$ and $1-\delta-\eta<\rho<1-\alpha$, and let $k=\lceil N^{\alpha}\rceil$, $P=\lfloor N^{\rho}\rfloor$ and $B=N^{1-2\delta-\eta}/(6r)$. Then $0<\alpha<1$ and $\rho>\delta>0$, so (H1) and (H2) hold for large $N$. Since $E\le k$ for $k\ge2$ and $P\ge8$, the left side of (H3) is at most $2k+\log N+2krP(c+c'+1)\log N=O(N^{\alpha+\rho}\log N)$, which is $o(N)$ because $\alpha+\rho<1$; so (H3) holds for large $N$. The error is at most $3rB/P+3r(c\log N+1)/P$. The first term is at most $\tfrac12N^{1-2\delta-\eta}/(N^{\rho}-1)$, which is $o(N^{-\delta})$ because $\rho>1-\delta-\eta$; the second is $O(N^{-\rho}\log N)$, which is $o(N^{-\delta})$ because $\rho>\delta$. The running time is at most $2^{N-k}N^{a}\le2^{N-N^{\delta}}N^{a}$, because $k\ge N^{\alpha}\ge N^{\delta}$.

\emph{Part (ii).} Let $K_1=200\,(4A+3)\,r\,(c+c'+1)$, so that $K=6rK_1/\varepsilon$, and let $k=\lceil A\log N\rceil$, $P=\lfloor N/(K_1\log N)\rfloor$ and $B=N/(K\log N)$. For large $N$, (H1) and (H2) hold and $P/2\ge\sqrt N$, so $\log(P/2)\ge\tfrac12\log N$ and
\[ E\le\frac{2k}{\log N}+1\le\frac{2(A\log N+1)}{\log N}+1\le2A+2,\qquad 2E-1\le4A+3. \]
Hence $(2E-1)\,r\,(P-1)\,(c+c'+1)\log N\le(4A+3)\,r\,(c+c'+1)\,N/K_1=N/200$. Since $2k+\log P\le(2A+1)\log N+2$ and $(N-k)/100\ge N/100-(A\log N+1)/100$, condition (H3) holds for large $N$. For the error, $3rB=\varepsilon N/(2K_1\log N)$ and $P\ge N/(K_1\log N)-1$, so $3rB/P\le(\varepsilon/2)(1+o(1))$, and $3r(c\log N+1)/P=O(\log^2N/N)$; the sum is at most $\varepsilon$ for large $N$. The running time is at most $2^{N-k}N^{a}\le2^{N}N^{a-A}$, because $k\ge A\log N$.
\end{proof}

\begin{remark}\label{rem:exp}
For $\delta<1/4$ the choice $\eta=2\delta$ is allowed in Corollary~\ref{cor:alg}(i) and gives the bound $2^{N^{1-4\delta}/(6r)}$ on the top integers. Part~(i) is not the sharpest form of this argument: put $k=\lceil N^{\delta}\rceil$ and $P=\lfloor\gamma N^{1-\delta}\rfloor$ with $\gamma=(1-\delta)/(800\,r\,(c+c'+1))$. For large $N$ we have $P/2\ge N^{(1-\delta)/2}$, so $2E-1\le4k/((1-\delta)\log N)+1$, and the left side of (H3) is at most $N/200+o(N)$; the conclusion of part~(i) then holds for top integers below $2^{\gamma N^{1-2\delta}/(6r)}$, with no $\eta$. The stated form keeps a bound that does not involve $c'$. In part~(ii) the factor $4A+3$ comes from the bound $\log(P/2)\ge\frac12\log N$; no attempt is made to optimize $K$, since it depends on the constant $c'$ of Theorem~\ref{thm:alg}, which comes from exponents that the cited results do not state.
\end{remark}

\begin{remark}\label{rem:cap}
Through Theorem~\ref{thm:alg}, for no choice of its parameters and for no $N\ge2$ does the method reach top integers of $N/\log N$ bits or more (such an integer has absolute value at least $2^{N/\log N-1}$, so every admissible $B$ exceeds $N/\log N-1$). Under (H1), (H2), (H3) we have $E\ge1$, so $(P-1)(c+c'+1)\log N\le(N-k)/100$ and $P<N/(100(c+c'+1)\log N)+1$, also for $k=1$; and the error bound of Theorem~\ref{thm:alg} is below $1$ only if $B<P/(3r)$. So Theorem~\ref{thm:alg} gives a nontrivial estimate (an error bound below $1$) only for $B<N/(300\,r\,(c+c'+1)\log N)+1/(3r)$. Since $r\ge1$ and $c+c'+1\ge3$, this bound is at most $N/(900\log N)+1/3$, which is at most $N/\log N-1$ for every $N\ge2$, because $N/\log N\ge3/\log3>1200/899$ for every integer $N\ge2$. The bound on $P$ comes from the number of gates of the list $\cG$: a polynomial of degree $p-1$ in $m\le N^c$ gates becomes up to $(m+1)^{p-1}\mu^{p-1}=2^{O(p\log N)}$ exact threshold gates, and Lemma~\ref{lem:table} accepts $2^{(N-k)/100}$ of them. The error bound of Lemma~\ref{lem:avg} cannot be improved by more than a constant factor for this estimator: if $Y$ is the constant form whose value is minus the product of $\tau$ distinct primes of $\cP$, then $|Y|\le2^{\tau\log P}$, the event $[Y=0]$ has probability $0$, and the average of $[p\mid Y]$ over $p\in\cP$ is $\tau/|\cP|$.
\end{remark}

\section{Average-case lower bounds at every large input length}\label{sec:avg}

For top weights of $n^{\beta}$ bits with $\beta<1$, Theorem~\ref{thm:alg} gives an average-case lower bound at every large input length (Theorem~\ref{thm:avg} below). It goes through a transfer theorem (Theorem~\ref{thm:transfer}), which turns an algorithm that estimates the acceptance probability of a conjunction of four circuits of a class within an inverse-polynomial error, with a saving of a fixed power of the input length, into such a bound for the class. In this section and in Appendix~\ref{app:transfer}, running times are those of random-access machines, as in \cite[Section~4.1]{CLW20}, where the model is not fixed further, and a \emph{dyadic rational} is a rational number with a finite binary expansion, written in binary. For $f\colon\{0,1\}^n\to\{0,1\}$ and $k\ge1$ let $f^{\oplus k}(x_1,\dots,x_k)=f(x_1)\oplus\dots\oplus f(x_k)$ on $\{0,1\}^{kn}$, and $\|g-f\|_1=\E_x|g(x)-f(x)|$.

\begin{definition}\label{def:class}
A \emph{circuit class} $\cC$ consists of binary strings called \emph{descriptions}; each description describes a \emph{$\cC$ circuit}, which has a number $n$ of inputs, a size (a positive integer) and computes a function $\{0,1\}^n\to\{0,1\}$. We say that $\cC$ is \emph{admissible with exponent $\kappa\ge1$} if there is $n_0$ such that the following hold for all $S\ge1$ and $n\ge n_0$, where `polynomial time' means time polynomial in $S$, $n$ and the length of the given description.
\begin{enumerate}
\item[(T)] From a description of a $\cC$ circuit $C$ of size $S$ on $n$ inputs one can compute in polynomial time a description, longer than the given one by at most $(Sn)^{\kappa}$ bits, of a $\cC$ circuit of size at most $S$ computing $\neg C$, and, for every assignment of constants to a proper subset of the inputs, a description, longer than the given one by at most $(Sn)^{\kappa}$ bits, of a $\cC$ circuit of size at most $S$ on the remaining inputs computing the restricted function.
\item[(D)] Every function computed by a $\cC$ circuit of size $S$ on $n$ inputs is computed by a $\cC$ circuit of size at most $S$ with a description of at most $(Sn)^{\kappa}$ bits. Whether a given string describes a $\cC$ circuit on $n$ inputs of size at most $S$ is decidable in polynomial time.
\item[(G)] Every $\cC$ circuit of size $S$ on $n$ inputs is computed by a Boolean circuit of size at most $(Sn)^{\kappa}$.
\end{enumerate}
\end{definition}

\begin{theorem}\label{thm:transfer}
Let $\cC$ be admissible with exponent $\kappa$. Let $a\ge1$, $\xi>0$ and $\zeta>4\xi$ be real numbers, and let $\psi\colon\mathbb{N}\to\mathbb{N}$ be a nondecreasing function with $1\le\psi(q)\le q^a$ for all $q\ge1$ that is computable from $q$ in time $\mathrm{poly}(q)$. There is a constant $\sigma_0$, depending only on $a$, $\xi$ and $\kappa$, such that the following holds. Suppose that a deterministic algorithm, given descriptions of at most $5q^{\kappa(a+2)}$ bits each of at most four $\cC$ circuits on $q$ inputs of size at most $\psi(q)$, outputs a dyadic rational within $q^{-\zeta}$ of the fraction of inputs on which all of them output~$1$, in time at most $2^q/q^{\sigma_0}$, for all sufficiently large $q$. Then there is a language $L\in\ENP$ such that for every sufficiently large $n$, every $\cC$ circuit on $n$ inputs of size at most
\[ \psi\bigl(\lfloor n/(2K_{\mathrm T}\log n)\rfloor\bigr) \]
agrees with $L$ on fewer than $(1/2+n^{-\xi})\,2^n$ inputs of length~$n$. Here $K_{\mathrm T}=\lceil6\xi/\delta_{\mathrm T}\rceil+1$ and $\delta_{\mathrm T}=(\cpcpp-\spcpp)^2/10^6$, with $\cpcpp,\spcpp$ the constants of Theorem~\ref{thm:pcpp2}.
\end{theorem}

The constant is $\sigma_0=5e_P\bigl(e_{\mathrm{MW}}(G+2)+G+1\bigr)+8\xi+K_{\mathrm{MW}}+K_{\mathrm{mod}}+10$ with $G=\lceil c_S(\kappa(a+1)+\xi+2)\rceil$, where $c_S$ is the constant of Theorem~\ref{thm:stv} and $e_P$, $e_{\mathrm{MW}}$, $K_{\mathrm{MW}}$ and $K_{\mathrm{mod}}$ are exponents hidden in the polynomial and polylogarithmic bounds of Theorems~\ref{thm:pcp} and~\ref{thm:pcpp2}; they are fixed in Appendix~\ref{app:transfer}, which contains the proof of Theorem~\ref{thm:transfer}.

\paragraph{Credit.} The transfer from algorithms for conjunctions of four circuits to average-case lower bounds at every large input length is due to Chen, Lyu and Williams \cite[Theorem~1.2]{CLW20}, who assume an algorithm with a saving of $2^{n^{\varepsilon}}$ for circuits of size $2^{n^{\varepsilon}}$; Theorem~\ref{thm:transfer} is a form with a saving of a fixed power of the input length and fixed polynomial size, and its proof (Appendix~\ref{app:transfer}) follows theirs, with \cite[Lemmas~3.8 and~6.2]{CLW20} restated with the parameters separated (Lemmas~\ref{lem:xor} and~\ref{lem:aop}). A transfer with inverse-polynomial error and a saving of a fixed power of the input length for wire-bounded $\mathrm{SYM}\circ\THR$ and $\THR\circ\THR$ circuits, including the short probabilistically checkable proof applied to the description of a guessed circuit, is in a manuscript of Nag \cite[Section~5]{Nag26a}.

\paragraph{The supplier.} Theorem~\ref{thm:alg} gives the algorithm that Theorem~\ref{thm:transfer} asks for, when the top integers are shorter than a fixed power of $N$ below~$1$.

\begin{corollary}\label{cor:poly}
Let $r\ge1$, $q\ge0$ and $c\ge1$ be integers, and let $\sigma>0$, $\zeta\in(0,1)$ and $\beta\in(0,1-\zeta)$ be real numbers. For all sufficiently large $N$, given inputs \textup{(a)--(c)} as in Theorem~\ref{thm:alg} in which all $|w_{j,i}|$ and $|t_j|$ are less than $2^{N^{\beta}}$, a deterministic algorithm outputs a dyadic rational within $N^{-\zeta}$ of $p^*$ in time at most $2^N/N^{\sigma}$, on random-access machines as in Section~\ref{sec:prelim} and on random-access machines as in this section.
\end{corollary}

\begin{proof}
Let $c'$ and $a_{\mathrm M}$ be the integers $c'$ and $a$ of Theorem~\ref{thm:alg} for $(r,q,c)$. Replacing $\sigma$ by $\lceil\sigma\rceil$ only strengthens the conclusion, so we may assume that $\sigma$ is an integer. A random-access machine with words of $O(\log T)$ bits simulates $T$ steps of a random-access Turing machine of Section~\ref{sec:prelim} within $T(\log T)^{O(1)}$ steps (it keeps the content of the address tape as an integer), and Section~\ref{sec:prelim} gives the converse within a factor $(\log T)^{O(1)}$; any such factor is at most a power of $N$ for $T\le2^N$, and $k$ below absorbs it; so there is an integer $b_0\ge1$, depending only on $r,q,c$, such that the algorithm of Theorem~\ref{thm:alg}, followed by the rounding below, takes at most $2^{N-k}N^{a_{\mathrm M}+b_0}$ steps on both machines, for every $N$, $k$, $P$ as in Theorem~\ref{thm:alg}. Put
\begin{gather*} k=\bigl\lceil(\sigma+a_{\mathrm M}+b_0+1)\log N\bigr\rceil,\qquad E_0=2(\sigma+a_{\mathrm M}+b_0+1)+3,\\ D=200\,(2E_0-1)\,r\,(c+c'+1),\qquad P=\Bigl\lfloor\frac{N}{D\log N}\Bigr\rfloor. \end{gather*}
Then $E_0$ and $D$ are integers, and $k$ (the least integer $j$ with $2^j\ge N^{\sigma+a_{\mathrm M}+b_0+1}$) and $P$ (the largest integer $P$ with $N^{DP}\le2^N$) are computed from $N$ in time polynomial in $N$. For all large $N$: (H1) holds, as $k=O(\log N)$, and (H2) holds, as $P\to\infty$. Since $P/2\ge N^{1/2}$ for large $N$, we have $\log(P/2)\ge\frac12\log N$, so $E=\lfloor k/\log(P/2)\rfloor+1\le2k/\log N+1\le2(\sigma+a_{\mathrm M}+b_0+1)+2/\log N+1\le E_0$. Hence the third term on the left of (H3) is at most $(2E_0-1)\,r\,(c+c'+1)\cdot\frac{N}{D\log N}\cdot\log N=N/200$, and (H3) holds once $2k+\log P+N/200\le(N-k)/100$, that is once $2.01\,k+\log P\le N/200$, which is true for large $N$ because $k$ and $\log P$ are $O(\log N)$.

Take $B=N^{\beta}$. Then $c\log N+1\le B$ and $P\ge N/(2D\log N)$ for large $N$, so the error bound of Theorem~\ref{thm:alg} is
\[ \frac{3r(B+c\log N+1)}{P}\ \le\ \frac{6rN^{\beta}\cdot2D\log N}{N}\ =\ 12rD\,N^{\beta-1}\log N\ \le\ \tfrac12N^{-\zeta}, \]
the last for large $N$ because $\beta-1<-\zeta$. Let $\rho$ be the output of Theorem~\ref{thm:alg}, replaced by $0$ if it is negative and by $1$ if it exceeds~$1$; since $p^*\in[0,1]$ this does not increase the error. The algorithm then writes the dyadic rational $\lfloor2^d\rho\rfloor/2^d$, $d=\lceil\zeta\log N\rceil+1$, by $d+1$ steps of binary long division; this adds less than $2^{-d}\le\frac12N^{-\zeta}$ to the error, and its cost is included in the bound $2^{N-k}N^{a_{\mathrm M}+b_0}$ above (the output $\rho$ has at most that many bits, and each step of long division is a comparison and a subtraction of numbers of at most that many bits plus $d+1$). So the error is at most $N^{-\zeta}$ and the time is at most $2^{N-k}N^{a_{\mathrm M}+b_0}\le2^NN^{-\sigma-1}\le2^N/N^{\sigma}$.
\end{proof}

Through Theorem~\ref{thm:alg}, an error $N^{-\zeta}$ needs $\zeta<1$: under (H1)--(H3) we have $P\le N/100+1\le N$, so the error bound of Theorem~\ref{thm:alg} is at least $3r(c\log N+1)/P\ge3/N$ for every choice of the parameters, even when all top integers are~$0$. Theorem~\ref{thm:transfer} needs $\zeta>4\xi$. This is why the next theorem has $\xi<1/4$ and top weights of fewer than $n^{1-4\xi}$ bits.

\paragraph{The class.} Fix rationals $a\ge1$ and $\beta\in(0,1)$. Let $\cE_{a,\beta}$ be the class whose descriptions are tuples $(b,n,(g_1,\dots,g_m),(w_1,\dots,w_m),t)$ with $b\in\{0,1\}$, $m\ge0$, each $g_i$ a threshold gate on $n$ inputs given by integer weights and an integer threshold, and integers $w_1,\dots,w_m,t$; every integer is written in binary with a sign bit. The described circuit computes $x\mapsto b\oplus[\sum_{i=1}^mw_ig_i(x)=t]$. Let $W$ be the largest bit length $\lceil\log(|z|+1)\rceil$ of an integer $z\in\{w_1,\dots,w_m,t\}$, and define the size of the circuit as
\[ S=\max\Bigl(1,\ m,\ \bigl\lceil(24W)^{a/\beta}\bigr\rceil\Bigr). \]
So size at most $q^a$ forces $m\le q^a$ and $W\le q^{\beta}/24$. The top bit length is charged inside the size so that substituting constants, which keeps the top integers, does not leave the class at a given size.

\begin{lemma}\label{lem:adm}
For all rationals $a\ge1$ and $\beta\in(0,1)$ the class $\cE_{a,\beta}$ is admissible with exponent $\kappa=3$.
\end{lemma}

\begin{proof}
(T). Negation flips $b$; the description and the size do not change. Substituting constants $\beta_i$ for the inputs $x_i$, $i\in J$, $J$ a proper subset, replaces each gate $[\sum_iu_ix_i\ge\tau]$ by $[\sum_{i\notin J}u_ix_i\ge\tau-\sum_{i\in J}u_i\beta_i]$; the new threshold has at most $\log(n+1)+1$ bits more than the old threshold and the deleted weights together, so each gate's description grows by at most $\log(n+1)+2$ bits. The top tuple is unchanged, so $m$, $W$ and $S$ are unchanged, and the description grows by at most $m(\log(n+1)+2)\le(Sn)^3$ bits. Both operations take polynomial time.

(D). Replace each $g_i$ by a gate with integer weights and threshold in the range $\pm n^n$ that computes the same function (Lemma~\ref{lem:muroga}); the top tuple is kept, so the size is unchanged. The description then has at most $C_0\bigl(mn^2\log n+(m+1)(W+1)+\log n\bigr)$ bits, for an absolute constant $C_0$. Since $a/\beta\ge1$ and $S\ge(24W)^{a/\beta}$, we have $W\le S/24$, and $m\le S$; so this is at most $C_0(Sn^2\log n+(S+1)(S+1)+\log n)\le(Sn)^3$ for all $S\ge1$ and all $n\ge n_0$. Syntax, $m$ and $W$ are read off in polynomial time. With $a/\beta=u/v$ in lowest terms, the size test $S\ge\lceil(24W)^{a/\beta}\rceil$ is the integer comparison $S^v\ge(24W)^u$, which takes polynomial time.

(G). Take Muroga equivalents as in (D). Each bottom gate is a Boolean circuit of size $O(n^2\log n)$ (add the selected weights, then compare). The top adds the selected $w_i$ with their signs, $m$ additions of numbers of $W+\lceil\log(m+1)\rceil+1$ bits, in $O(m(W+\log m))$ gates, then tests equality with $t$ and adds $b$ modulo~$2$. The total is $O(mn^2\log n+m(W+\log m)+W)\le(Sn)^3$ for $n\ge n_0$.
\end{proof}

\begin{theorem}\label{thm:avg}
For every real $c\ge1$, every real $\xi\in(0,1/4)$ and every real $\beta\in(0,1-4\xi)$ there is a language $L\in\ENP$ such that for every sufficiently large $n$, every function $F\colon\{0,1\}^n\to\{0,1\}$ of the form
\[ F(x)\ =\ b\oplus\Bigl[\,\sum_{i=1}^{m}w_i\,g_i(x)=t\,\Bigr], \]
where $b\in\{0,1\}$, $m\le n^c$, every $g_i$ is a threshold gate or an exact threshold gate on $n$ inputs with real weights and a real threshold, $w_1,\dots,w_m$ are integers with $|w_i|<2^{n^{\beta}}$, and $t$ is an integer, agrees with $L$ on fewer than $(1/2+n^{-\xi})\,2^n$ inputs of length~$n$.
\end{theorem}

\begin{proof}
Choose a real $\zeta$ with $4\xi<\zeta<1-\beta$, a rational $\beta_1$ with $\beta<\beta_1<1-\zeta$, and a rational $a>c$; so $a>1>\beta_1$. Let $\psi(q)=\lfloor q^a\rfloor$, which is nondecreasing, at least~$1$ and at most $q^a$ for $q\ge1$, and computable in time $\mathrm{poly}(q)$ (for $a=u/v$ it is the largest integer $\tau$ with $\tau^v\le q^u$). Let $\sigma_0$ be the constant of Theorem~\ref{thm:transfer} for $(a,\xi,\kappa=3)$.

\emph{The hypothesis of Theorem~\ref{thm:transfer} for $\cE_{a,\beta_1}$} (admissible with $\kappa=3$ by Lemma~\ref{lem:adm}). Let $q\ge5$ be large and let descriptions of at most four $\cE_{a,\beta_1}$ circuits on $q$ inputs of size at most $\psi(q)$ be given, each of at most $5q^{3(a+2)}$ bits. If none is given, output~$1$. Otherwise circuit $j$ has $m_j\le q^a$ bottom gates and top integers of bit length $W_j\le q^{\beta_1}/24$, so of absolute value less than $2^{q^{\beta_1}}$; its bottom integers have at most $5q^{3(a+2)}$ bits, so absolute value at most $2^{q^{c_{\mathrm M}}}$ with $c_{\mathrm M}=\lceil3(a+2)\rceil+1$; and the union of the bottom gates of all given circuits has at most $4q^a\le q^{c_{\mathrm M}}$ gates. Over this union list let $Y_j=\sum_iw_{j,i}g_i-t_j$, with coefficient $0$ on the gates of the other circuits, and repeat a circuit if fewer than four are given. Circuit $j$ outputs $b_j\oplus[Y_j=0]$, so with $r=4$, no parities and $\Phi(v_1,\dots,v_4)=\bigwedge_j(v_j\oplus b_j)$, the number $p^*$ of Theorem~\ref{thm:alg} is the fraction of inputs on which all given circuits output~$1$. Corollary~\ref{cor:poly} with $r=4$, no parities, $c=c_{\mathrm M}$, $\sigma=\sigma_0+1$, this $\zeta$ and $\beta_1$ in place of $\beta$, at $N=q$, outputs a dyadic rational within $q^{-\zeta}$ of $p^*$ in time at most $2^q/q^{\sigma_0+1}$. Reading the descriptions and building the forms takes time $\mathrm{poly}(q)$, so the total is at most $2^q/q^{\sigma_0}$ for large $q$.

\emph{The lower bound.} Theorem~\ref{thm:transfer} gives $L\in\ENP$ such that for every large $n$, every $\cE_{a,\beta_1}$ circuit on $n$ inputs of size at most $\psi(n')$, $n'=\lfloor n/(2K_{\mathrm T}\log n)\rfloor$, agrees with $L$ on fewer than $(1/2+n^{-\xi})2^n$ inputs of length~$n$. Let $F$ be as in the theorem; we write $F$ as such a circuit.

(i) An exact threshold gate $h=[u\cdot x=\theta]$ is $g-g'$ with $g=[u\cdot x\ge\theta]$ and $g'=[u\cdot x>\theta]$, and $g'$ is a threshold gate on Boolean inputs (Section~\ref{sec:prelim}, Gates). So $\sum_iw_ig_i$ is a sum over at most $2m\le2n^c$ threshold gates, with top weights $w_i$ and $-w_i$, of absolute value less than $2^{n^{\beta}}$.

(ii) Replace each threshold gate by a gate with integer data computing the same function (Lemma~\ref{lem:muroga}).

(iii) Let $R<2m\cdot2^{n^{\beta}}$ be the sum of the absolute values of the top weights. If $|t|>R$, the top sum never equals $t$ and $F\equiv b$; replace $t$ by $R+1$, which computes the same function. Now every top integer has absolute value at most $R+1$, so bit length $W\le\log(R+2)+1\le n^{\beta}+\log(2\max(m,1))+2\le n^{\beta}+c\log n+3$.

(iv) For large $n$ we have $n'\ge n/(3K_{\mathrm T}\log n)$, so, as $a>c$,
\[ \psi(n')\ \ge\ \Bigl(\frac{n}{3K_{\mathrm T}\log n}\Bigr)^{a}-1\ \ge\ 2n^c\qquad\text{and}\qquad\psi(n')^{\beta_1/a}\ \ge\ \Bigl(\frac{n}{4K_{\mathrm T}\log n}\Bigr)^{\beta_1}\ \ge\ 24\bigl(n^{\beta}+c\log n+3\bigr), \]
the second because $\beta_1>\beta$. So the number of bottom gates is at most $\psi(n')$ and, $\psi(n')$ being an integer, $\lceil(24W)^{a/\beta_1}\rceil\le\psi(n')$: the circuit has size at most $\psi(n')$. Hence $F$ agrees with $L$ on fewer than $(1/2+n^{-\xi})2^n$ inputs of length~$n$.
\end{proof}

\paragraph{Scope.} Theorem~\ref{thm:avg} is for every large $n$ and bounds the agreement, not only exact computation; the language depends on $c$, $\xi$ and $\beta$, and the threshold for `sufficiently large' is not computed (it depends on exponents of the cited results). For $\xi<1/24$ it is implied by Theorem~\ref{thm:main}, with $\IP_{\lfloor n/2\rfloor}$ on the first $2\lfloor n/2\rfloor$ input bits in place of $L$ and with no bound on the top weights: for odd $n$, fixing the last input bit to the better of its two values keeps the agreement and gives a function of the same form on $n-1$ inputs; then Theorem~\ref{thm:main} applies with $c+1$ in place of $c$ (as $n^c\le\lfloor n/2\rfloor^{c+1}$ for large $n$) and with some $\xi'\in(\xi,1/24)$ in place of $\xi$, and $\lfloor n/2\rfloor^{-\xi'}<n^{-\xi}$ for all large $n$. For $1/24\le\xi<1/4$ the inequality of \cite[Theorem~1.1]{Ant26} with $\alpha=n^{-\xi}$ holds for all large $n$ at every size $s\ge1$ (each logarithmic factor is at least $1+\xi\log n$, and $\alpha^{-6}\ge n^{1/4}$) and excludes nothing, so Theorem~\ref{thm:main} does not give Theorem~\ref{thm:avg} in this range. Theorem~\ref{thm:avg} gives nothing for top weights of $n/(K\log n)$ bits, for any constant $K$, and nothing for unrestricted top weights.

\paragraph{Deduction of Theorem~\ref{thm:main}.} The proof writes $F$ as an $\ETHR\circ\ETHR$ circuit, turns it into a $\THR\circ\THR$ circuit of polynomial size by \cite[Proposition~18(4)]{CW19} (a statement about families of functions, from which a uniform exponent is obtained by contradiction), and applies \cite[Theorem~1.1]{Ant26} with $\alpha=n^{-\xi}$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $E=[\sum_iw_ig_i=t]$, so that $F=b\oplus E$. By Lemma~\ref{lem:muroga} every threshold gate on $2n$ inputs computes the same function as one with integer weights and threshold in the range $\pm(2n)^{2n}$, which has a description of polynomially many bits, so by Lemma~\ref{lem:hp}(ii) there is an absolute constant $c_1$ such that every threshold gate on $2n$ inputs is a sum of at most $(2n)^{c_1}$ exact threshold gates of which at most one outputs $1$ on each input. Substituting these sums into the top sum (the weight $w_i$ of a threshold gate $g_i$ goes to each of its terms) writes $E$ as an $\ETHR\circ\ETHR$ circuit with at most $n^c(2n)^{c_1}\le n^{c_2}$ bottom gates and the same top threshold, for $c_2=c+c_1+1$ and all large $n$. Next, there is a constant $\kappa_1$, depending only on $c$, such that for all large $n$ every $\ETHR\circ\ETHR$ circuit on $2n$ inputs with at most $n^{c_2}$ bottom gates (real bottom weights and thresholds, integer top weights and threshold) is computed by a $\THR\circ\THR$ circuit with at most $n^{\kappa_1}$ gates. Otherwise there would be lengths $n_1<n_2<\cdots$ and such circuits $E_j$ on $\{0,1\}^{2n_j}$ such that every $\THR\circ\THR$ circuit computing $E_j$ has more than $n_j^{\,j}$ gates; the family of functions equal to $E_j$ at length $2n_j$ and to the constant $0$ at the other lengths has $\ETHR\circ\ETHR$ circuits of polynomial size but no $\THR\circ\THR$ circuits of polynomial size, contrary to \cite[Proposition~18(4)]{CW19}. If $b=1$, replace the output gate $[\ell\ge\theta]$ by $[-\ell>-\theta]$, a threshold gate on the Boolean values it reads (Section~\ref{sec:prelim}, Gates); this computes $F$ with the same number of gates. Now suppose that $F$ agrees with $\IP_n$ on at least $(1/2+n^{-\xi})4^n$ inputs, and apply \cite[Theorem~1.1]{Ant26} with $\alpha=n^{-\xi}$ and $s\le n^{\kappa_1}$. Each of $\log(2/\alpha)$, $\log(2sn)$ and $\log(2sn/\alpha)$ is at most $1+(\kappa_1+2)\log n\le(\kappa_1+3)\log n$, so $c_0n^{1/4}\le(\kappa_1+3)^4n^{6\xi}\log^4n$, which is false for large $n$ because $6\xi<1/4$. Finally $n^{-\xi}<1/2$ for large $n$, so $F\ne\IP_n$.
\end{proof}

\paragraph{Questions.}

\begin{question}\label{q:bits}
Is there an algorithm as in Corollary~\ref{cor:alg}(ii), with a constant error and a saving of a fixed power of $N$, for top integers of $N$ bits, or of $N^{1+\varepsilon}$ bits? By Remark~\ref{rem:cap} this needs a test for $[Y=0]$ whose error does not grow like $B/P$, or a way to evaluate sums of products of threshold gates on all inputs whose cost is not the number of products.
\end{question}

\begin{question}\label{q:thr}
Is there an algorithm as in Theorem~\ref{thm:alg} with the events $[Y_j(x)=0]$ replaced by $[Y_j(x)\ge0]$, for circuits with more than $N^{5/2}$ gates, the size up to which \cite{CTW26} prove their lower bound? The proof above replaces the test $Y=0$ by a test on the residue of $Y$ modulo $p$. For $Y$ ranging over a set of integers that contains $-p$ and $0$, the event $Y\ge0$ is not a function of that residue.
\end{question}

\begin{question}\label{q:avg}
Does Theorem~\ref{thm:avg} hold for some $\xi\ge1/4$, or for top weights of $n/(K\log n)$ bits for some constant $K$? Through Corollary~\ref{cor:poly} the proof needs $\zeta<1$, and Theorem~\ref{thm:transfer} needs $\zeta>4\xi$.
\end{question}

\appendix
\section{Proof of the transfer theorem}\label{app:transfer}

\paragraph{Cited results.} The proof uses three further published results, restated from the places cited; Theorem~\ref{thm:stv} is quoted for size bounds of the form $n^G$, the only case used.

\begin{theorem}[{Sudan, Trevisan and Vadhan \cite{STV01}, as stated in \cite[Lemma~3.9]{CLW20}}]\label{thm:stv}
There is a constant $c_S\ge1$ and, for every integer $G\ge1$, a constant $\kappa_S\ge1$ such that for every $n$ and every $f\colon\{0,1\}^n\to\{0,1\}$ that has no Boolean circuit of size $n^G$, there is a function $g\colon\{0,1\}^{n'}\to\{0,1\}$ with $n'\le\kappa_Sn$ such that no Boolean circuit of size $n^{G/c_S}$ agrees with $g$ on at least a $1/2+n^{-G/c_S}$ fraction of its inputs. The truth table of $g$ is computable from the truth table of $f$ in time $2^{O(n)}$.
\end{theorem}

\begin{theorem}[{PCP of proximity, \cite[Lemma~3.11]{CLW20}}]\label{thm:pcpp2}
There are constants $0<\spcpp<\cpcpp<1$ and a polynomial-time transformation that, given a Boolean circuit $V$ on $n$ inputs of size $S_V\ge n$, outputs a $2$-SAT instance $F$ on a variable set $Y\cup Z$ with $|Y|\le\mathrm{poly}(n)$ and $|Z|\le\mathrm{poly}(S_V)$, such that for every $x\in\{0,1\}^n$:
\begin{enumerate}[(i)]
\item if $V(x)=1$, then some assignment $Z^x$ to $Z$, computable from $x$ in $\mathrm{poly}(S_V)$ time, together with $Y=\EncP(x)$ satisfies at least a $\cpcpp$ fraction of the clauses of $F$;
\item if $V(x)=0$, then no assignment to $Z$ together with $Y=\EncP(x)$ satisfies more than an $\spcpp$ fraction of the clauses of $F$.
\end{enumerate}
The number of clauses of $F$ is a power of~$2$, and each bit $\EncP_j(x)$ is the parity of at most $n/2$ bits of $x$.
\end{theorem}

\begin{theorem}[{Refuter, \cite[Definitions~4.1 and~4.2, Theorem~4.6]{CLW20}}]\label{thm:refuter}
For every time-constructible function $T$ with $n\le T(n)\le2^{\mathrm{poly}(n)}$ there are a nondeterministic algorithm $\AFS^T$ running in time $O(T(n))$ and a deterministic algorithm $R_T$ with access to a SAT oracle, running in time $\mathrm{poly}(T(n))$, such that for every nondeterministic machine $M$ that runs in time $o(T(n))$ and guesses at most $n/10$ bits on inputs of length $n$, and for every sufficiently large $n$, the output $R_T(M,1^n)$ is a string $x\in\{0,1\}^n$ with $\AFS^T(x)\ne M(x)$.
\end{theorem}

\paragraph{Two lemmas.} In both, a \emph{sum} is a function $P=\alpha_0+\sum_{i=1}^{M}\alpha_iC_i$ on $\{0,1\}^n$ with real coefficients $\alpha_i$ and Boolean functions $C_i$; its \emph{mass} is $\sum_{i=0}^{M}|\alpha_i|$, the constant term included, and $M$ is its number of terms.

\begin{lemma}[XOR lemma with terms and mass separated; after {\cite[Lemma~3.8]{CLW20}}]\label{lem:xor}
Let $f\colon\{0,1\}^n\to\{0,1\}$, $\delta\in(0,1/2)$, $k\ge1$ and $\varepsilon_k=(1-\delta)^{k-1}(1/2-\delta)$. Let $C$ be a Boolean function on $kn$ inputs that agrees with $f^{\oplus k}$ on at least a $1/2+\varepsilon_k$ fraction of the inputs. Then there is a sum $Q=\alpha_0+\sum_{i=1}^{M}\alpha_iC_i$ with values in $[0,1]$ and $\|Q-f\|_1\le\delta$ such that $M\le5n/(\delta\varepsilon_k)^2$, the mass of $Q$ is at most $1/\varepsilon_k$, and every $C_i$ is obtained from $C$ or from $\neg C$ by substituting constants for all inputs outside one of the $k$ blocks of $n$ inputs.
\end{lemma}

\begin{proof}
For a set $R$ of blocks and an assignment $\rho$ of constants to the inputs in the blocks of $R$, write $C|_\rho$ for the restricted function. We define functions $C^{(j)}$ on $jn$ inputs for $j=k,k-1,\dots$, each equal to $C|_\rho$ or to $\neg C|_\rho$ for an assignment $\rho$ to $k-j$ blocks, such that $C^{(j)}$ agrees with $f^{\oplus j}$ on at least a $1/2+\varepsilon_j$ fraction of the inputs. Put $C^{(k)}=C$. Given $C^{(j)}$ with $j\ge2$, write its input as $(y,z)$ with $y\in\{0,1\}^n$ and $z\in\{0,1\}^{(j-1)n}$, and let $T(y)=\Pr_z[C^{(j)}(y,z)=f^{\oplus j}(y,z)]$, so that $\E_yT(y)\ge1/2+\varepsilon_j$. Note that $\varepsilon_j/(1-\delta)=\varepsilon_{j-1}$ and $f^{\oplus j}(y,z)=f(y)\oplus f^{\oplus(j-1)}(z)$.

\emph{Case 1: $|T(y)-1/2|>\varepsilon_{j-1}$ for some $y$.} Fix such a $y$. If $T(y)>1/2+\varepsilon_{j-1}$, the function $z\mapsto C^{(j)}(y,z)\oplus f(y)$ agrees with $f^{\oplus(j-1)}$ on more than a $1/2+\varepsilon_{j-1}$ fraction of the inputs; if $T(y)<1/2-\varepsilon_{j-1}$, the function $z\mapsto C^{(j)}(y,z)\oplus f(y)\oplus1$ does. Let $C^{(j-1)}$ be that function; it is $C|_{\rho'}$ or $\neg C|_{\rho'}$ for an assignment $\rho'$ to $k-j+1$ blocks. Continue with $j-1$.

\emph{Case 2: $|T(y)-1/2|\le\varepsilon_{j-1}$ for every $y$.} Stop at this $j$.

If the process reaches $j=1$, then $C^{(1)}$ agrees with $f$ on at least a $1/2+\varepsilon_1=1-\delta$ fraction of the inputs, and $Q=C^{(1)}$ has one term, mass $1\le1/\varepsilon_k$ and $\|Q-f\|_1\le\delta$. Otherwise the process stops in Case~2 at some $j\ge2$. Let $\eta=\delta\varepsilon_j/(2(1-\delta))$ and $M=\lceil2(n+1)/(\delta\varepsilon_j)^2\rceil$, and draw $z_1,\dots,z_M$ independently and uniformly from $\{0,1\}^{(j-1)n}$. For a fixed $y$ the average $\widetilde T(y)=\frac1M\,|\{i:C^{(j)}(y,z_i)=f(y)\oplus f^{\oplus(j-1)}(z_i)\}|$ has mean $T(y)$, and by Hoeffding's inequality $\Pr[|\widetilde T(y)-T(y)|\ge\eta]\le2e^{-2\eta^2M}\le2e^{-(n+1)}<2^{-n}$, because $2\eta^2M\ge(n+1)/(1-\delta)^2\ge n+1$. By the union bound over the $2^n$ values of $y$ we can fix $z_1,\dots,z_M$ with $|\widetilde T(y)-T(y)|\le\eta$ for all $y$. Then $\E_y\widetilde T(y)\ge1/2+\varepsilon_j-\eta$, and $|\widetilde T(y)-1/2|\le\varepsilon_{j-1}+\eta=r/2$ for all $y$, where $r=\varepsilon_j(2+\delta)/(1-\delta)$. Let $\widetilde P(y)=(\widetilde T(y)-1/2)/r+1/2\in[0,1]$. Then
\[ \E_y\widetilde P(y)\ \ge\ \frac{\varepsilon_j-\eta}{r}+\frac12\ =\ \frac{2-3\delta}{2(2+\delta)}+\frac12\ =\ 1-\frac{2\delta}{2+\delta}\ \ge\ 1-\delta. \]
Put $b_i=f^{\oplus(j-1)}(z_i)$ and
\[ Q(y)\ =\ \frac{1}{rM}\sum_{i=1}^{M}\bigl[C^{(j)}(y,z_i)\ne b_i\bigr]+\Bigl(\frac12-\frac1{2r}\Bigr). \]
If $f(y)=1$, then $C^{(j)}(y,z_i)\ne b_i$ exactly when $C^{(j)}(y,z_i)=f(y)\oplus b_i$, so $Q(y)=\widetilde P(y)$; if $f(y)=0$, the two events are complementary and $Q(y)=1-\widetilde P(y)$. In both cases $Q(y)\in[0,1]$ and $|Q(y)-f(y)|=1-\widetilde P(y)$, so $\|Q-f\|_1=1-\E_y\widetilde P(y)\le\delta$. The $i$th term of $Q$ is $y\mapsto C^{(j)}(y,z_i)$ if $b_i=0$ and its negation if $b_i=1$, which is $C$ or $\neg C$ with constants substituted for all inputs outside one block. The number of terms is $M\le4n/(\delta\varepsilon_j)^2+1\le5n/(\delta\varepsilon_k)^2$, as $n\ge1$, $\varepsilon_j\ge\varepsilon_k$ and $\delta\varepsilon_k<1$. The mass is $1/r+|1/2-1/(2r)|$. If $r\le1$ this is at most $3/(2r)=3(1-\delta)/(2(2+\delta)\varepsilon_j)\le3/(4\varepsilon_j)\le1/\varepsilon_k$; if $r>1$ it is $1/2+1/(2r)<1\le1/\varepsilon_k$. (So the mass is at most $3/(4\varepsilon_k)$; the rounder $1/\varepsilon_k$ of the statement is what Appendix~\ref{app:transfer} uses.)
\end{proof}

\begin{lemma}[Products of sums; after {\cite[Lemma~6.2]{CLW20}}]\label{lem:aop}
Let $1\le j\le4$ and let $P_1,\dots,P_j$ be sums on $\{0,1\}^q$, $P_i=\alpha_{i,0}+\sum_{l=1}^{M}\alpha_{i,l}C_{i,l}$, of masses $\Lambda_1,\dots,\Lambda_j$. Suppose that for every choice of at most four of the functions $C_{i,l}$ a number is given that is within $\eta$ of the fraction of inputs on which all the chosen functions are~$1$. Then a number within $\eta\,\Lambda_1\cdots\Lambda_j$ of $\E_x[P_1(x)\cdots P_j(x)]$ is obtained from at most $(M+1)^j$ of the given numbers by $(M+1)^j$ multiplications of at most five numbers and one summation.
\end{lemma}

\begin{proof}
Expand the product: $\E_x\prod_iP_i=\sum_{(l_1,\dots,l_j)}\prod_i\alpha_{i,l_i}\cdot\E_x\prod_{i:\,l_i\ge1}C_{i,l_i}$, the sum over all tuples in $\{0,\dots,M\}^j$. For a tuple with all $l_i=0$ the expectation is $1$. For every other tuple it is the fraction of inputs on which the at most four functions $C_{i,l_i}$, $l_i\ge1$, are all~$1$; replace it by the given number. The error is at most $\eta\sum_{(l_1,\dots,l_j)}\prod_i|\alpha_{i,l_i}|=\eta\prod_i\Lambda_i$.
\end{proof}

Throughout this appendix, $\cC$, $\kappa$, $a$, $\xi$, $\zeta$ and $\psi$ are as in Theorem~\ref{thm:transfer}, and `large' means larger than a constant that depends only on these and on the cited results. The letters $m$ (the input length of the language $L$, and $L_m$ is $L$ on $\{0,1\}^m$), $M$, $N$, $k$, $p$, $T$, $R$, $\ell$, $\lambda$, $\Lambda$, $\delta'$, $F$, $V$, $Y$, $Z$ and $u$ have the meanings given in this appendix, not those of Sections~1--4; $\ell_0$ is the number $\ell$ of inputs in Theorem~\ref{thm:pcp}.

\subsection{Constants and parameters}\label{sub:param}

Let $c_S$ be the constant of Theorem~\ref{thm:stv}, $\kappa_S$ its second constant for the integer $G$ defined below, and $\cpcpp,\spcpp$ those of Theorem~\ref{thm:pcpp2}; put $\Delta=\cpcpp-\spcpp\in(0,1)$, $\delta_{\mathrm T}=\Delta^2/10^6$ and $K_{\mathrm T}=\lceil6\xi/\delta_{\mathrm T}\rceil+1$. Let $e_P\ge1$ be an exponent such that the instance $F$ of Theorem~\ref{thm:pcpp2} has at most $S_V^{e_P}$ clauses for all large $S_V$. The exponents $e_{\mathrm{MW}}$, $K_{\mathrm{MW}}$ and $K_{\mathrm{mod}}$ that belong to Theorem~\ref{thm:pcp} are fixed in Section~\ref{sub:source}. Put
\[ G=\lceil c_S(\kappa(a+1)+\xi+2)\rceil,\qquad e_V=e_{\mathrm{MW}}(G+2)+G+1,\qquad \sigma_0=5e_Pe_V+8\xi+K_{\mathrm{MW}}+K_{\mathrm{mod}}+10 . \]

\emph{Rational constants.} The machine constructed below is one fixed machine, so every number it compares with must be computable. Fix rationals $\delta'\in(0,\delta_{\mathrm T}]$ and $\xi_+\in[\xi,\xi+1/2)$ with $4\xi_+<\zeta$ and $6\xi_+/\delta'<K_{\mathrm T}$; they exist because $\zeta>4\xi$ and $K_{\mathrm T}>6\xi/\delta_{\mathrm T}$. Fix rationals $\tau_P\in[2\delta',3\delta']$ and $\tau_F\in[\cpcpp-4\delta',\cpcpp-3\delta']$.

\emph{Lengths.} For an input length $m\ge3$ let $q_0(m)=\lfloor m/(K_{\mathrm T}\log_2m)\rfloor$. Since $x/\log_2x$ is increasing for $x\ge3$ with derivative less than~$1$, the function $q_0(\cdot)$ is nondecreasing and takes every sufficiently large integer value. For such a value $q_0$ let $N=2^{q_0}$, let $\mbar=\mbar(q_0)$ be the largest $m$ with $q_0(m)=q_0$, and let $j_t=\lfloor\mbar/(2K_{\mathrm T}\log_2\mbar)\rfloor$ and $\psi_t=\psi(j_t)$. All of these are computed from $q_0$ in time $\mathrm{poly}(q_0)$ by comparisons of integers: $q_0(m)\le q_0$ if and only if $2^m<m^{K_{\mathrm T}(q_0+1)}$, and $j_t$ is the largest $j$ with $\mbar^{2K_{\mathrm T}j}\le2^{\mbar}$. For large $q_0$:
\begin{enumerate}[(s1)]
\item $\mbar\le2K_{\mathrm T}q_0\log_2q_0\le q_0^2$, and $j_t\le(q_0+1)/2\le q_0$, so $\psi_t\le \psi(q)$ for every $q\ge q_0$ and $\psi_t\le q_0^a$;
\item for every $m$ with $q_0(m)=q_0$ we have $m\le\mbar$, hence $\lfloor m/(2K_{\mathrm T}\log_2m)\rfloor\le j_t$ and $\psi(\lfloor m/(2K_{\mathrm T}\log_2m)\rfloor)\le \psi_t$.
\end{enumerate}
For the first bound in (s1): $\mbar/(K_{\mathrm T}\log_2\mbar)<q_0+1$, while $x=2K_{\mathrm T}q_0\log_2q_0$ has $x/(K_{\mathrm T}\log_2x)=2q_0\log_2q_0/\log_2x>q_0+1$ for large $q_0$.

\emph{Amplification.} Let $\varepsilon_j=(1-\delta')^{j-1}(1/2-\delta')$, let $k$ be the least integer with $\varepsilon_k\le\mbar^{-\xi_+}$, and $\Lambda=1/\varepsilon_k$; these are computed by comparing rational powers of integers. For large $q_0$ we have $k\ge2$, so $\varepsilon_k>(1-\delta')\mbar^{-\xi_+}$ and
\begin{equation}\label{eq:Lambda}
\mbar^{\,\xi_+}\ \le\ \Lambda\ <\ 2\,\mbar^{\,\xi_+},\qquad k\ \le\ (2\xi_+/\delta')\log_2\mbar ,
\end{equation}
the last because $\ln(1/(1-\delta'))\ge\delta'$. (The same comparison gives the sharper $k<(\xi_+\ln2/\delta')\log_2\mbar$; the rounder bound is kept, since it enters only through the choice of $K_{\mathrm T}$, that is, through the argument of $s$ in Theorem~\ref{thm:transfer}.)

\subsection{The source language and its verifier}\label{sub:source}

Let $T(N)=N^2$ and let $\AFS=\AFS^T$ and $R=R_T$ be the algorithms of Theorem~\ref{thm:refuter}. Let $\lambda=\lambda(q_0)=q_0^{G+1}$. For large $q_0$, a Boolean circuit with $q_0$ inputs and at most $q_0^G$ gates has a description of fewer than $\lambda$ bits; pad descriptions to length exactly $\lambda$ and write $\langle B\rangle$ for the padded description of $B$ and $\mathrm{tt}(B)\in\{0,1\}^N$ for its truth table. Let $U(x,y)$ be the following verifier: if $|x|$ is not of the form $\lambda(q_0)$, or $x$ is not a padded description $\langle B\rangle$ of such a circuit, reject; otherwise compute $\mathrm{tt}(B)$ and run $\AFS$ on it with its nondeterministic choices read from $y$. Computing $\mathrm{tt}(B)$ takes $N\cdot q_0^{O(G)}$ steps, so on inputs $x$ of length $\lambda(q_0)$ the verifier $U$ runs in time $O(N^2)$ on a random-access machine, and some $y$ makes $U(\langle B\rangle,y)$ accept if and only if $\AFS$ accepts $\mathrm{tt}(B)$.

Theorem~\ref{thm:pcp} does not name the machine model of its verifier. A change between random-access machines and multitape machines costs a factor polylogarithmic in the running time (the proof sketch of \cite[Theorem~1.1]{BSV14} begins with such a conversion), so we fix an exponent $K_{\mathrm{mod}}\ge0$ such that, for large $q_0$, Theorem~\ref{thm:pcp} applies to $U$ on inputs of length $\lambda(q_0)$ with the time bound $T_U=N^2q_0^{K_{\mathrm{mod}}}$, the string $y$ padded to length $T_U$.

Apply Theorem~\ref{thm:pcp} to $U$ and $x=\langle B\rangle$, with $d=G+1$ and with the time bound $T_U$ on inputs of length $\lambda(q_0)$ and $2^{n}$ on inputs of every other length $n$, on which $U$ rejects at once (since $\log_2T_U\ge2q_0$, we have $\lambda=q_0^{G+1}\le(\log_2T_U)^{G+1}$, and $T_U$ is computed from $\lambda$ in time $\mathrm{poly}(\lambda)$): in time $\mathrm{poly}(\lambda,\log T_U)=q_0^{O(G)}$ we obtain an oracle circuit $C_{\langle B\rangle}^{O}$ on $\ell_0$ inputs. Fix exponents $e_{\mathrm{MW}}\ge1$ and $K_{\mathrm{MW}}\ge0$ such that, for large $q_0$, this circuit has at most $(\lambda\log_2T_U)^{e_{\mathrm{MW}}}$ gates and $2^{\ell_0}\le T_U(\log_2T_U)^{K_{\mathrm{MW}}}$; they exist by Theorem~\ref{thm:pcp}(i). Let $\ell=\max\{\ell_0,2q_0\}$. Let $D_B$ be the oracle circuit on $\ell$ inputs $u=(z,z')\in\{0,1\}^{\ell_0}\times\{0,1\}^{\ell-\ell_0}$ that computes the negation of $C_{\langle B\rangle}$ on $z$, ignores $z'$, and in which every oracle gate, with query $v\in\{0,1\}^{\ell_0}$, is replaced by an oracle gate on $\ell$ inputs with query $(v,0^{\ell-\ell_0})$. So for an oracle $O\colon\{0,1\}^{\ell}\to\{0,1\}$,
\[ D_B^{O}(z,z')\ =\ \neg\,C_{\langle B\rangle}^{O_0}(z),\qquad\text{where } O_0(v)=O(v,0^{\ell-\ell_0}). \]
For large $q_0$ the following hold.
\begin{enumerate}[(B1)]
\item $2q_0\le\ell\le3q_0$ and $2^{\ell}\le N^2q_0^{K_{\mathrm{MW}}+K_{\mathrm{mod}}+1}$, because $\log_2T_U=2q_0+K_{\mathrm{mod}}\log_2q_0\le3q_0$ and so $2^{\ell_0}\le N^2q_0^{K_{\mathrm{mod}}}(3q_0)^{K_{\mathrm{MW}}}\le N^2q_0^{K_{\mathrm{MW}}+K_{\mathrm{mod}}+1}$.
\item $D_B$ has at most $(\lambda\log_2T_U)^{e_{\mathrm{MW}}}+2\le2\cdot3^{e_{\mathrm{MW}}}q_0^{e_{\mathrm{MW}}(G+2)}$ gates, oracle gates included, because $\lambda\log_2T_U\le3q_0^{G+2}$; the two additional gates are the negation and a constant~$0$.
\item If $\AFS$ accepts $\mathrm{tt}(B)$, some oracle $O$ makes $D_B^{O}(u)=1$ for every $u$: take $O(v,v')=O_0(v)$ for an oracle $O_0$ as in Theorem~\ref{thm:pcp}(ii).
\item If $\AFS$ rejects $\mathrm{tt}(B)$, then for every oracle $O$ the function $D_B^{O}$ is~$1$ on at most a $1/\lambda$ fraction of $\{0,1\}^{\ell}$, by Theorem~\ref{thm:pcp}(iii) applied to $O_0$, with $n=\lambda$.
\end{enumerate}

\subsection{The weak machine}\label{sub:machine}

The nondeterministic machine $\AW$ works as follows on an input $w\in\{0,1\}^N$.
\begin{enumerate}[1.]
\item If $N$ is not a power of~$2$, or $q_0=\log_2N$ is below the constant from which all `large $q_0$' statements of this appendix hold, reject. Compute $\mbar$, $\psi_t$, $k$, $\Lambda$ and the numbers $M_D$, $M$, $p$ defined in step~5.
\item Guess a string of $\lambda$ bits; reject unless it is a padded description $\langle B\rangle$ of a Boolean circuit with $q_0$ inputs and at most $q_0^G$ gates and $\mathrm{tt}(B)=w$.
\item Compute $D_B$. Guess a Boolean circuit $C_{\mathrm{or}}$ on $\ell$ inputs with at most $\ell^G$ gates, and let $V=D_B^{C_{\mathrm{or}}}$ be the Boolean circuit on $\ell$ inputs obtained by replacing every oracle gate by a copy of $C_{\mathrm{or}}$. By (B1) and (B2) its size is at most $2\cdot3^{e_{\mathrm{MW}}}q_0^{e_{\mathrm{MW}}(G+2)}\cdot(3q_0)^G\le q_0^{e_V}$. If $V$ has fewer than $\ell$ gates, add unused gates up to $\ell$.
\item Apply Theorem~\ref{thm:pcpp2} to $V$. This gives a $2$-SAT instance $F$ with $m_{\mathrm{cl}}\le q_0^{e_Pe_V}$ clauses, $m_{\mathrm{cl}}$ a power of~$2$. Write every clause as an OR of two literals (a clause with one literal $l$ as $l\vee l$). An \emph{occurrence} is a pair $o=(i,h)$ of a clause $i$ and a slot $h\in\{1,2\}$; $X_o$ denotes the variable in that slot. There are $2m_{\mathrm{cl}}$ occurrences.
\item Let $n_f=\ell+\log_2m_{\mathrm{cl}}+1$, $M_D=\lceil5n_f/(\delta'\varepsilon_k)^2\rceil$, $M=2m_{\mathrm{cl}}M_D$ and $p=\lceil\log_2(12(M+1)/\delta')\rceil$. For every variable $X$ that occurs in $F$, guess a sum $T_X=\alpha_0+\sum_{i=1}^{M'}\alpha_iC_i$ on $\{0,1\}^{\ell}$ with $M'\le M$ terms, where every $C_i$ is given by a description of at most $4(\psi_t\mbar)^{\kappa}$ bits, every coefficient is a dyadic rational with $p$ binary digits after the point, and the mass is at most $\Lambda$. Reject unless every description describes a $\cC$ circuit on $\ell$ inputs of size at most $\psi_t$ (checked by~(D)) and the mass bound holds.
\item Compute numbers $\widetilde P$ and $\widetilde F$ that estimate
\[ \bar P=\E_u\E_o\,\pi_o(u),\qquad \bar F=\E_u\E_i\,\tCons_i(u), \]
where $u$ is uniform in $\{0,1\}^{\ell}$, $o$ is a uniform occurrence, $i$ a uniform clause, and
\begin{itemize}
\item $\pi_o=T_X^2(1-T_X)^2$ if $X_o=X\in Z$, and $\pi_o=(\EncP_j-T_X)^2$ if $X_o=X$ is the variable $Y_j\in Y$;
\item $\tCons_i=1-(1-\tilde l_{i,1})(1-\tilde l_{i,2})$, where $\tilde l_{i,h}=T_X$ if the literal in slot $h$ of clause $i$ is the variable $X$, and $\tilde l_{i,h}=1-T_X$ if it is $\neg X$.
\end{itemize}
Each expectation over $u$ is computed by Lemma~\ref{lem:aop}, with the numbers it needs supplied by the algorithm of the hypothesis, each truncated to $q_0$ binary digits after the point: $T^2(1-T)^2=T^2-2T^3+T^4$ is a combination of three products of at most four sums; $\tCons_i$ is, according to the signs of its two literals, one of $T_1+T_2-T_1T_2$, $1-T_1+T_1T_2$, $1-T_2+T_1T_2$, $1-T_1T_2$ in the sums $T_1,T_2$ of its two slots; and for $\pi_o=(\EncP_j-T_X)^2$ the machine runs over all assignments $\beta$ to the set $S_j$ of at most $\ell/2$ input bits on which $\EncP_j$ depends, restricts the circuits of $T_X$ to the remaining $\ell-|S_j|$ inputs by~(T), computes $e-2e\,\E[T_X|_\beta]+\E[(T_X|_\beta)^2]$ with $e=\EncP_j(\beta)$, and averages over $\beta$.
\item Accept if and only if $\widetilde P\le\tau_P$ and $\widetilde F\ge\tau_F$.
\end{enumerate}

\subsection{Accuracy and running time}\label{sub:time}

\emph{The calls are legal.} Every call of the algorithm of the hypothesis is on at most four $\cC$ circuits on $q$ inputs with $q=\ell$ or $q=\ell-|S_j|$, so $q_0\le\ell/2\le q\le\ell$ by (B1). Their size is at most $\psi_t\le \psi(q)$ by (s1). Their descriptions have at most $4(\psi_t\mbar)^{\kappa}+(\psi_t\ell)^{\kappa}\le5(\psi_t\mbar)^{\kappa}$ bits by~(T), as $\ell\le3q_0\le\mbar$, and $5(\psi_t\mbar)^{\kappa}\le5q^{\kappa(a+2)}$ because $\psi_t\le q_0^a\le q^a$ and $\mbar\le q_0^2\le q^2$ by (s1).

\emph{Accuracy.} Each supplied number is within $\eta=q^{-\zeta}+2^{-q_0}\le2q_0^{-\zeta}$ of the true fraction. Every guessed sum has mass at most $\Lambda$, and $\Lambda\ge1$. By Lemma~\ref{lem:aop} the estimate of $\E[T^2(1-T)^2]$ has error at most $(\Lambda^2+2\Lambda^3+\Lambda^4)\eta\le4\Lambda^4\eta$, the estimate of $\E[(e-T|_\beta)^2]$ has error at most $(2\Lambda+\Lambda^2)\eta\le3\Lambda^2\eta$, and the estimate of $\E[\tCons_i]$ has error at most $(2\Lambda+\Lambda^2)\eta\le3\Lambda^2\eta$. By \eqref{eq:Lambda} and (s1), $4\Lambda^4\eta\le128\,\mbar^{\,4\xi_+}q_0^{-\zeta}\le128\,(2K_{\mathrm T}q_0\log_2q_0)^{4\xi_+}q_0^{-\zeta}\le\delta'/4$ for large $q_0$, because $\zeta>4\xi_+$. As $\widetilde P$ and $\widetilde F$ are averages of such estimates,
\begin{equation}\label{eq:acc}
|\widetilde P-\bar P|\le\delta'/4\qquad\text{and}\qquad|\widetilde F-\bar F|\le\delta'/4 .
\end{equation}

\emph{Time.} Steps 1 to~4 and the checks of step~5 take time $N\cdot q_0^{O(G)}+\mathrm{poly}(q_0)$, since all descriptions have $\mathrm{poly}(q_0)$ bits. In step~6 there are $3m_{\mathrm{cl}}$ expectations (one per occurrence and one per clause), each a combination of at most three products, each product needing at most $(M+1)^4$ supplied numbers. A supplied number for circuits on $\ell$ inputs costs at most $2^{\ell}/\ell^{\sigma_0}\le2^{\ell}/q_0^{\sigma_0}$; for an occurrence of a variable of $Y$ the $2^{|S_j|}$ assignments $\beta$ cost at most $2^{|S_j|}\cdot2^{\ell-|S_j|}/q_0^{\sigma_0}=2^{\ell}/q_0^{\sigma_0}$ together. By \eqref{eq:Lambda}, $M_D\le5\cdot3q_0\cdot4\mbar^{2\xi_+}/\delta'^2+1$, and $\mbar^{2\xi_+}\le q_0^{2\xi_++o(1)}$ with $2\xi_++1<2\xi+2$, so $M+1\le2m_{\mathrm{cl}}q_0^{2\xi+2}$ for large $q_0$. With $m_{\mathrm{cl}}\le q_0^{e_Pe_V}$ and (B1), the calls cost at most
\[ 9m_{\mathrm{cl}}\cdot16\,m_{\mathrm{cl}}^4q_0^{8\xi+8}\cdot\frac{N^2q_0^{K_{\mathrm{MW}}+K_{\mathrm{mod}}+1}}{q_0^{\sigma_0}}\ \le\ 144\,N^2q_0^{\,5e_Pe_V+8\xi+K_{\mathrm{MW}}+K_{\mathrm{mod}}+9-\sigma_0}\ =\ \frac{144\,N^2}{q_0} . \]
The remaining work in step~6 is the restriction of descriptions and arithmetic on dyadic rationals of $\mathrm{poly}(q_0)$ bits, $\mathrm{poly}(q_0)$ steps for each of the at most $q_0^{O(1)}\cdot2^{\ell/2}\le N\,q_0^{O(1)}$ groups of numbers. So $\AW$ runs in time $o(N^2)$. Its guesses are $\langle B\rangle$, $C_{\mathrm{or}}$ and the sums, $\mathrm{poly}(q_0)\le N/10$ bits. Hence $\AW$ satisfies the hypothesis on the machine in Theorem~\ref{thm:refuter} for $T(N)=N^2$.

\subsection{Soundness}\label{sub:sound}

\emph{Claim: for large $N$, if $\AFS$ rejects $w$ then $\AW$ rejects $w$.} Suppose $\AFS$ rejects $w$ and some branch accepts with $B$, $C_{\mathrm{or}}$ and sums $(T_X)$. Then $\mathrm{tt}(B)=w$, so by (B4) the circuit $V$ outputs~$1$ on at most a $1/\lambda$ fraction of $\{0,1\}^{\ell}$. By step~7 and \eqref{eq:acc}, $\bar P\le\tau_P+\delta'/4\le4\delta'$ and $\bar F\ge\tau_F-\delta'/4\ge\cpcpp-5\delta'$.

For each $u$ define a Boolean assignment: $Y_j=\EncP_j(u)$, and a variable $X\in Z$ gets the bit nearest to $T_X(u)$ (the bit~$0$ in case of a tie). For an occurrence $o$ let $d_o(u)$ be $T_{X_o}(u)$ minus the bit assigned to $X_o$. Every real $\tau$ satisfies $\min(|\tau|,|1-\tau|)\le2|\tau(1-\tau)|$: for $\tau\in[0,1/2]$ because $1-\tau\ge1/2$, for $\tau<0$ because $|1-\tau|>1$, and for the other $\tau$ by the symmetry $\tau\mapsto1-\tau$. So $d_o^2\le4\pi_o$ for an occurrence of a variable of $Z$, and $d_o^2=\pi_o$ for an occurrence of a variable of $Y$; hence $\E_u\E_od_o^2\le4\bar P\le16\delta'$.

The polynomial $g(\tau_1,\tau_2)=1-(1-\tilde l_1)(1-\tilde l_2)$ of a clause, with $\tilde l_h=\tau_h$ or $1-\tau_h$, is affine in each variable. At a Boolean point $(\beta_1,\beta_2)$ its partial derivatives lie in $\{-1,0,1\}$ and its mixed derivative is $\pm1$, so $|g(\beta_1+d_1,\beta_2+d_2)-g(\beta_1,\beta_2)|\le|d_1|+|d_2|+|d_1d_2|$. Averaging over clauses and $u$, with $\E_u\E_o|d_o|\le(\E_u\E_od_o^2)^{1/2}\le4\sqrt{\delta'}$ and $|d_1d_2|\le(d_1^2+d_2^2)/2$, the fraction of clauses satisfied by the Boolean assignments, averaged over $u$, is at least
\[ \bar F-8\sqrt{\delta'}-16\delta'\ \ge\ \cpcpp-21\delta'-8\sqrt{\delta'} . \]
On the other hand the assignments have $Y=\EncP(u)$, so by Theorem~\ref{thm:pcpp2}(ii) this average is at most $\spcpp+1/\lambda$. Hence $\Delta\le1/\lambda+21\delta'+8\sqrt{\delta'}$. But $\delta'\le\Delta^2/10^6$ gives $8\sqrt{\delta'}\le0.008\,\Delta$ and $21\delta'\le0.000021\,\Delta$, and $1/\lambda<\Delta/10$ for large $q_0$; the right-hand side is less than $\Delta$, a contradiction.

\subsection{The refuted input and three cases}\label{sub:cases}

By Section~\ref{sub:time} and Theorem~\ref{thm:refuter}, for every large $N=2^{q_0}$ the string $w=R(\AW,1^N)\in\{0,1\}^N$ satisfies $\AW(w)\ne\AFS(w)$; by Section~\ref{sub:sound}, $\AFS$ accepts $w$ and $\AW$ rejects $w$. Regard $w$ as a function on $q_0$ bits. Exactly one of three cases holds.

\emph{Case 1a: no Boolean circuit with at most $q_0^G$ gates computes $w$.} Theorem~\ref{thm:stv} gives $g_{1a}$ on $n_{1a}\le\kappa_Sq_0$ bits with which no Boolean circuit of size $q_0^{G/c_S}$ agrees on a $1/2+q_0^{-G/c_S}$ fraction of the inputs.

\emph{Case 1b: some such circuit exists, and for the first one, $B$, no Boolean circuit $C_{\mathrm{or}}$ with at most $\ell^G$ gates makes $D_B^{C_{\mathrm{or}}}$ identically~$1$.} (`First' is in lexicographic order of descriptions, here and below.) Since $\AFS$ accepts $\mathrm{tt}(B)=w$, by (B3) some oracle makes $D_B^{O}$ identically~$1$; let $O^*$ be the first such oracle, as a truth table of length $2^{\ell}$. It has no Boolean circuit with at most $\ell^G$ gates, so Theorem~\ref{thm:stv} gives $g_{1b}$ on $n_{1b}\le\kappa_S\ell$ bits with which no Boolean circuit of size $\ell^{G/c_S}$ agrees on a $1/2+\ell^{-G/c_S}$ fraction of the inputs.

\emph{Case 2: some $C_{\mathrm{or}}$ with at most $\ell^G$ gates makes $V=D_B^{C_{\mathrm{or}}}$ identically~$1$;} take the first. By Theorem~\ref{thm:pcpp2}(i), for every $u\in\{0,1\}^{\ell}$ the assignment $Y=\EncP(u)$, $Z=Z^u$ satisfies at least a $\cpcpp$ fraction of the clauses. Define $f\colon\{0,1\}^{n_f}\to\{0,1\}$ by letting $f(o,u)$ be the bit that this assignment gives to the variable $X_o$, where the first $\log_2m_{\mathrm{cl}}+1$ bits name the occurrence $o$.

\emph{Claim A. In Case~2, $\|f-Q\|_1>\delta'$ for every sum $Q=\alpha_0+\sum_{i=1}^{M_D}\alpha_iC_i$ with values in $[0,1]$ and mass at most $\Lambda$ in which every $C_i$ is a $\cC$ circuit on $n_f$ inputs of size at most $\psi_t$ with a description of at most $3(\psi_t\mbar)^{\kappa}$ bits.}

Suppose $\|f-Q\|_1\le\delta'$ for such a $Q$. For a variable $X$ that occurs in $F$ let $T^*_X(u)$ be the average of $Q(o,u)$ over the occurrences $o$ of $X$. Each $Q(o,\cdot)$ is $Q$ with constants substituted for its first $\log_2m_{\mathrm{cl}}+1$ inputs, so by~(T) it is a sum of at most $M_D$ $\cC$ circuits on $\ell$ inputs of size at most $\psi_t$ with descriptions of at most $3(\psi_t\mbar)^{\kappa}+(\psi_tn_f)^{\kappa}\le4(\psi_t\mbar)^{\kappa}$ bits ($n_f\le3q_0\le\mbar$). Hence $T^*_X$ has values in $[0,1]$, at most $2m_{\mathrm{cl}}M_D=M$ terms and mass at most $\Lambda$. All occurrences of $X$ carry the same bit $f(o,u)$, so by the triangle inequality inside each average,
\[ \E_u\E_o|T^*_{X_o}(u)-f(o,u)|\ \le\ \E_u\E_o|Q(o,u)-f(o,u)|\ =\ \|Q-f\|_1\ \le\ \delta' . \]
For $\tau\in[0,1]$ and a bit $e$ we have $\tau^2(1-\tau)^2\le\min(\tau,1-\tau)\le|\tau-e|$ and $(e-\tau)^2\le|e-\tau|$, so the value $\bar P^*$ of $\bar P$ for the sums $T^*_X$ is at most $\delta'$. A clause polynomial has partial derivatives of absolute value at most~$1$ on $[0,1]^2$, and for every $u$ the bits $f(o,u)$ satisfy at least a $\cpcpp$ fraction of the clauses, so the value $\bar F^*$ of $\bar F$ is at least $\cpcpp-2\delta'$.

Now round every coefficient of every $T^*_X$ toward zero to a multiple of $2^{-p}$ and call the result $T_X$. The mass does not grow, and $|T_X-T^*_X|\le(M+1)2^{-p}\le\delta'/12$ everywhere; put $\rho=\delta'/12$. On $[-\rho,1+\rho]$ the functions $\tau\mapsto\tau^2(1-\tau)^2$ and $\tau\mapsto(e-\tau)^2$ have derivatives of absolute value at most $2\cdot\frac14\cdot\frac76\le1$ and $2(1+\rho)\le3$, and a clause polynomial changes by at most $2(1+\rho)\rho\le3\rho$ when both arguments move by at most $\rho$ inside $[-\rho,1+\rho]^2$. So every term of $\bar P$ and $\bar F$ moves by at most $3\rho=\delta'/4$: for the sums $T_X$ we get $\bar P\le\frac54\delta'$ and $\bar F\ge\cpcpp-\frac94\delta'$. The tuple $(B,C_{\mathrm{or}},(T_X))$ is a legal sequence of guesses of $\AW$ on $w$, and on this branch \eqref{eq:acc} gives $\widetilde P\le\frac32\delta'<\tau_P$ and $\widetilde F\ge\cpcpp-\frac52\delta'>\tau_F$. So $\AW$ accepts $w$, a contradiction. This proves Claim~A.

\emph{Consequence of Claim~A.} Let $\widehat C$ be a $\cC$ circuit on $kn_f$ inputs of size $S\le \psi_t$, and suppose that it agrees with $f^{\oplus k}$ on at least a $1/2+\varepsilon_k$ fraction of the inputs. By~(D) we may assume that its description has at most $(S\,kn_f)^{\kappa}$ bits. Lemma~\ref{lem:xor}, with $n=n_f$ and $\delta'$ in the place of $\delta$, gives a sum $Q$ with values in $[0,1]$, $\|Q-f\|_1\le\delta'$, at most $5n_f/(\delta'\varepsilon_k)^2\le M_D$ terms and mass at most $\Lambda$, whose terms are $\widehat C$ or $\neg\widehat C$ with constants substituted for all inputs outside one block. By~(T), applied once for the negation and once for the constants, each term is a $\cC$ circuit on $n_f$ inputs of size at most $\psi_t$ with a description of at most $3(S\,kn_f)^{\kappa}\le3(\psi_t\mbar)^{\kappa}$ bits; here $kn_f\le\mbar$ by \eqref{eq:length} below. This contradicts Claim~A. Hence, in Case~2,
\begin{equation}\label{eq:case2}
\parbox{0.86\textwidth}{every $\cC$ circuit on $kn_f$ inputs of size at most $\psi_t$ agrees with $f^{\oplus k}$ on fewer than a $\tfrac12+\varepsilon_k$ fraction of the inputs.}
\end{equation}

\subsection{The language}\label{sub:language}

\emph{Lengths.} By step~4 and (B1), $n_f\le3q_0$ for large $q_0$. For every large $m$ with $q_0(m)=q_0$, using \eqref{eq:Lambda}, $q_0\le m/(K_{\mathrm T}\log_2m)$ and $\mbar\le2m$ (from (s1)),
\begin{equation}\label{eq:length}
kn_f\ \le\ \frac{6\xi_+}{\delta'}\,q_0\log_2\mbar\ \le\ \frac{6\xi_+}{\delta'K_{\mathrm T}}\cdot m\cdot\frac{\log_2(2m)}{\log_2m}\ \le\ m ,
\end{equation}
because $6\xi_+/\delta'<K_{\mathrm T}$. Also $n_{1a}\le\kappa_Sq_0\le m$ and $n_{1b}\le3\kappa_Sq_0\le m$ for large $m$.

\emph{Definition of $L$.} On an input of length $m$ below the constant from which the `large $m$' statements of this appendix hold, output~$0$. On an input $y$ of large length $m$: compute $q_0=q_0(m)$ and $N=2^{q_0}$; compute $w=R(\AW,1^N)$; decide which case of Section~\ref{sub:cases} holds and compute the truth table of $g_{1a}$, of $g_{1b}$, or of $f$; output $g_{1a}$, $g_{1b}$ or $f^{\oplus k}$ on the first $n_{1a}$, $n_{1b}$ or $kn_f$ bits of $y$ respectively. All of this takes time $2^{O(q_0)}$ with a SAT oracle: $R$ runs in time $\mathrm{poly}(N)$; the first circuit $B$, the first oracle $O^*$ and the first circuit $C_{\mathrm{or}}$ are found by prefix search with oracle queries about objects of size $\mathrm{poly}(N)$, since $2^{\ell}\le N^2q_0^{K_{\mathrm{MW}}+K_{\mathrm{mod}}+1}$ and the condition that $D_B^{O}$ is identically~$1$ is checked by enumerating $\{0,1\}^{\ell}$; the assignments $Z^u$ are computed in polynomial time; and Theorem~\ref{thm:stv} produces its truth tables in time $2^{O(\ell)}$. Since $q_0\le m$, $L\in\ENP$.

\emph{Hardness.} Let $m$ be large, $q_0=q_0(m)$, and let $C'$ be a $\cC$ circuit on $m$ inputs of size $S\le \psi(\lfloor m/(2K_{\mathrm T}\log_2m)\rfloor)$ that agrees with $L_m$ on at least $(1/2+m^{-\xi})2^m$ inputs. By (s2), $S\le \psi_t$, and $S\le m^a$. The value $L_m(y)$ depends only on a prefix of $y$, so by averaging there are constants for the remaining inputs such that the restricted function agrees with the function of the prefix on at least a $1/2+m^{-\xi}$ fraction of its inputs.

In Case~2, by~(T) the restricted function is computed by a $\cC$ circuit on $kn_f$ inputs of size at most $S\le \psi_t$, and it agrees with $f^{\oplus k}$ on at least a $1/2+m^{-\xi}\ge1/2+\mbar^{-\xi_+}\ge1/2+\varepsilon_k$ fraction of the inputs, as $m\le\mbar$ and $\xi\le \xi_+$. This contradicts \eqref{eq:case2}.

In Cases~1a and~1b, by~(G) the circuit $C'$ is computed by a Boolean circuit of size at most $(Sm)^{\kappa}\le m^{\kappa(a+1)}$, and substituting constants does not increase the size of a Boolean circuit. Since $G/c_S\ge\kappa(a+1)+\xi+2$ and $q_0\ge m^{1-o(1)}$, for large $m$ we have $m^{\kappa(a+1)}\le q_0^{G/c_S}\le\ell^{G/c_S}$ and $q_0^{-G/c_S}\le m^{-\xi}$. So the restricted Boolean circuit has size at most $q_0^{G/c_S}$ and agrees with $g_{1a}$ (respectively $g_{1b}$) on at least a $1/2+q_0^{-G/c_S}$ (respectively $1/2+\ell^{-G/c_S}$) fraction of the inputs, contradicting Case~1a (respectively Case~1b).

In every case we have a contradiction. So for every sufficiently large $m$, every $\cC$ circuit on $m$ inputs of size at most $\psi(\lfloor m/(2K_{\mathrm T}\log_2m)\rfloor)$ agrees with $L_m$ on fewer than $(1/2+m^{-\xi})2^m$ inputs, which proves Theorem~\ref{thm:transfer}. \qed

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. Corrections are posted as new versions of this record. Reference \cite{Ant26} is by Anthropic, the developer of the AI models that produced this note; it is used only for Theorem~\ref{thm:main} and the comparisons with it, and Theorems~\ref{thm:alg} and~\ref{thm:avg} do not depend on it.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Fable 5.2 posed the question, proved Theorem~\ref{thm:alg} and wrote most of the text; Claude Opus 5.5 proved Section~\ref{sec:avg} and rebuilt the note around Anthropic's note on inner product. Other Claude instances re-derived the proofs, Claude Sonnet 5.5 read the text for readability and scope, OpenAI models checked the proofs of an earlier form, and Google's Gemini read a draft; the corrections are applied. These checks are not peer review.

\end{document}